\documentclass[11pt,a4paper]{article}
\newcommand{\runhead}{Quartic Liouville signs in affine families}
\newcommand{\runauthor}{Brice Pouly}
\newcommand{\runfoot}{}

\usepackage[a4paper,top=25mm,bottom=25mm,left=25mm,right=25mm,headheight=23pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype,xcolor,fancyhdr,titlesec,needspace}
\definecolor{ink}{HTML}{172C43}
\definecolor{sea}{HTML}{06675E}
\definecolor{minor}{HTML}{465760}
\usepackage{hyperref}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,bookmarksnumbered=true,pdfauthor={Brice Pouly}}
\renewcommand{\headrulewidth}{0.3pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\sffamily\large\bfseries\color{ink}}{\color{sea}\thesection}{.75em}{}
\titleformat{\subsection}{\sffamily\normalsize\bfseries\color{ink}}{\color{sea}\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .7ex minus .3ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .3ex}{.85ex}

\newcommand{\PP}{\mathbb P}

\newcommand{\ind}{\mathbf 1}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\om}{\omega}

\newcommand{\lb}{\mathcal L}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\U}{\mathcal U}
\newcommand{\Y}{\mathcal Y}
\DeclareMathOperator{\li}{li}
\DeclareMathOperator{\sfpart}{sf}

\hypersetup{pdftitle={Quartic Liouville signs in affine prime–almost-prime families}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Lk}{\mathcal L^\kappa_\alpha}
\newcommand{\rk}{\mathcal R^\kappa_\alpha}
\newcommand{\best}{\kappa_{\rm best}}
\newcommand{\dm}{\dd\mu}
\newcommand{\sd}{\mathcal S}
\hypersetup{pdfinfo={DOI={10.5281/zenodo.25165479}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Quartic Liouville signs in affine\\[3pt] prime–almost-prime families\par}
\vspace{9pt}
{\large Brice Pouly\par}
\vspace{4pt}
{\small\color{minor} Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\vspace{2pt}
\noindent\textbf{Abstract.}
Let $s=n(n+1)/2$, $t=9s+1$, $p=ds-1$ and $m=dt+1$.
For $H\le d<2H$ with $d\equiv2\pmod4$, we count primes $p$ for which
$m$ is a rough prime or semiprime, either directly or after removing one small prime.
Uniformly in $n\le(\log H)^K$ for fixed $K>0$, the count in family $i$
lies between $(0.4492451-o(1))\U_i(n)$ and $(5.968545+o(1))\U_i(n)$,
where $\U_{\rm I}(n)$ is the singular series
times $x/\log^2 x$ for $x=H/4$ and $\U_{\rm II}(n)=\U_{\rm I}(n)\log\log x$.
The second estimate holds after summation over the removed prime. We adapt Zhu's variable sieve
level to affine residue classes and grouped products of primes.
At level $1/2$ with constant switched coefficient $4$, we prove that the
classical interval half-weight uniquely maximizes a specified additive
functional up to null sets. We give a quadratic deficit bound and exhibit a
two-band quadratic weight that exceeds this maximum under the same estimates.
At ratio $8/9$, even with the best available split on each switched region,
every additive profile in our comparison gives a negative lower coefficient.
The quadratic weight gives a positive one.

Each pair $(n,d)$ has weight $1/n$. Transferring a known quartic estimate
on fixed progressions gives each sign of $\lambda(p+1)\lambda(m-1)$ a lower
limiting share of at least $2.52334\%$ in each family on intervals of origins
in a fixed residue class with divergent harmonic mass. Keeping prime cofactors
and requiring $q_1\le q_2^b$ for composite ones $q_1q_2$ with $q_1\le q_2$,
we obtain $0.27821\%$ at $b=9/10$ and $0.00838\%$ at $b=8/9$.

\section{Two ways of sampling the sign}\label{sec:setup}
Write $\lambda(r)=(-1)^{\Omega(r)}$, counting prime factors with multiplicity. We use $\omega(r)$ for the number of distinct prime factors and $\tau_k(r)$ for the number of ordered factorizations into $k$ positive integers, with $\tau=\tau_2$. For positive integers $n$ put
\[
 C(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2).
\]
Suppose that an origin $n$ is counted once for every successful prime search on a line depending on $n$. Could the searches at origins of one sign so outnumber those at the other origins that almost every success has the same sign? To rule this out we need both a lower and an upper bound for the number of successes at each origin. Their common local factor depends on the prime divisors of three explicit integers.

Fix $K>0$. As $H\to\infty$, use the conventions
\begin{equation}\label{eq:setup}
 x=H/4,\qquad 1\le n\le(\log H)^K,\qquad H\le d=4j+2<2H.
\end{equation}
All logarithms are natural. Define
\begin{equation}\label{eq:forms}
 s=\tfrac12 n(n+1),\qquad t=9s+1,\qquad p=ds-1,\qquad m=dt+1.
\end{equation}
Since $(3n+1)(3n+2)=2t$ and $n(n+1)=2s$, complete multiplicativity gives
\begin{equation}\label{eq:transport}
 \lambda(p+1)\lambda(m-1)=\lambda(s)\lambda(t)=C(n),\qquad p+m=d(10s+1).
\end{equation}

For a finite example take $H=6$, $K=4$ and $n=2,8$, the origins in
$[2,8]$ congruent to $2$ modulo $6$. At $n=2$, the choices $d=6,10$
give $(17,13^2)$ and $(29,281)$, both with sign $+1$. At $n=8$,
$d=6$ gives composite $p=215$, while $d=10$ gives $(359,3251)$
with sign $-1$. In the first family below, allowing the square gives
the positive sign a mass of $1/2+1/2=1$ against $1/8$ for the negative
sign. Its share is $8/9$. Counting each origin just once with weight
$1/n$ would give $4/5$.

\newpage
\subsection{The signed proportions}
Write $P^-(r)$ for the least prime divisor of $r>1$. In each row of Table~\ref{tab:sets} require $p$ to be prime and $1\le\Omega(R)\le2$. The letter $\ell$ in the second row denotes a prime. We call an admissible pair $(n,d)$ a witness.
\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Family & Cofactor & Additional restrictions & Unit per origin \\
\midrule
I & $R=m$ & $P^-(R)\ge H^{1/11}$ & $Y_s$ \\
II & $R=m/\ell$ & $11<\ell\le x^{1/100}$, $\ell\mid m$, $P^-(R)\ge(x/\ell)^{1/11}$ & $Y_s\log\log x$ \\
\bottomrule
\end{tabular}
\caption{The two populations. In family II, $m$ has three prime factors when $R$ is composite.}\label{tab:sets}
\end{table}

In family II every prime divisor of $R$ exceeds $x^{1/100}$ for large $x$. Thus $\ell$ is unique and divides $m$ exactly once. In family I no such $\ell$ occurs. The two counts have different orders of magnitude.

For $0<b\le1$, retain every prime $R$ and those composite $R=q_1q_2$, $q_1\le q_2$ prime factors, for which $q_1\le q_2^b$. Write $N_i(n;b)$ for the number of retained $d$ in family $i$. With both products over primes, put
\begin{equation}\label{eq:Y}
 Y_s=\SSS(s)\frac{x}{\log^2 x},\qquad
 \SSS(s)=4\prod_{r>2}\left(1-\frac1{(r-1)^2}\right)
 \prod_{\substack{r>2\\r\mid st(s+t)}}\frac{r-1}{r-2}.
\end{equation}
Denote the two units in the table by $\U_i(n)$.
Let $\mathcal N_H$ consist of the integers in an interval within the range \eqref{eq:setup}, restricted to any one fixed residue class modulo any fixed positive integer. Require $\sum_{n\in\mathcal N_H}1/n\to\infty$. The interval can vary with $H$.

The class need not be reduced. Define
\[
 B_0=\frac{196567331}{402653184},\qquad \rho=\frac{1-B_0}{2},\qquad
 L_*=0.4492451,\qquad U=5.968545.
\]
For $8/9\le b\le1$ let
\begin{equation}\label{eq:cost}
 C_b=\int_{b/(1+b)}^{1/2}\frac{44\dd v}{(14-5v)v(1-v)},\qquad
 L_b=L_*-C_b,\qquad f_b(r)=\frac{rL_b}{rL_b+(1-r)U}.
\end{equation}
The term $C_b$ bounds the cost of discarding semiprimes with factors too close in size. The smallest $L_b$ in this interval is $L_{8/9}>0.00145565$.

\begin{thm}\label{th:signs}
For each fixed $8/9\le b\le1$, each $i\in\{\mathrm I,\mathrm{II}\}$ and each $\sigma\in\{-1,1\}$,
\begin{equation}\label{eq:signs}
 \liminf_{H\to\infty}
 \frac{\sum_{n\in\mathcal N_H,\ C(n)=\sigma}N_i(n;b)/n}
 {\sum_{n\in\mathcal N_H}N_i(n;b)/n}
 \ \ge\ f_b(\rho).
\end{equation}
\end{thm}
\noindent Every successful $d$ counts. Giving each witness weight $1/(nN_i(n;b))$ would recover the harmonic law of the origins as soon as every count is positive. In the example above, a ratio exponent $b<1$ removes the square $13^2$. The positive share then drops to $4/5$ under the original weights.

Table~\ref{tab:shares} compares three choices of sieve level. Each entry is rounded down independently. A dash means that the estimate gives no positive guarantee. The fixed split uses level $13/25$ on the strip in Section~\ref{sec:weight}. There is no explicit threshold for $H$. Composite cofactors alone could account for the entire lower bound.

\begin{table}[!ht]
\centering\small
\caption{Lower bounds for each sign in each family, by choice of sieve level after switching.}\label{tab:shares}
\smallskip
\begin{tabular}{@{}crrrr@{}}
\toprule
$b$ & Level $1/2$ & Fixed split & Variable split & $L_b$ in \eqref{eq:cost}\\
\midrule
$1$     & $2.2573\%$&$2.3687\%$&$2.52334\%$&$0.4492451$\\
$12/13$ & $0.4623\%$&$0.6480\%$&$0.82474\%$&$0.1443189$\\
$11/12$ & $0.3029\%$&$0.4953\%$&$0.67476\%$&$0.1178959$\\
$10/11$ & $0.1125\%$&$0.3129\%$&$0.49570\%$&$0.0864553$\\
$19/21$ & $0.0026\%$&$0.2077\%$&$0.39250\%$&$0.0683841$\\
$\mathbf{9/10}$ & --- &$0.0911\%$&$\mathbf{0.27821\%}$&$0.0484163$\\
$26/29$ & --- &$0.0061\%$&$0.19494\%$&$0.0338980$\\
$\mathbf{8/9}$ & --- &---&$\mathbf{0.00838\%}$&$0.0014556$\\
\bottomrule
\end{tabular}
\end{table}
\Needspace{12\baselineskip}
\subsection{Counting first, transferring second}
The arithmetic statement underlying Theorem~\ref{th:signs} is uniform even at a single origin. It uses no cancellation of Liouville values.
\begin{thm}\label{th:count}
Uniformly in \eqref{eq:setup}, in each of the two populations,
\begin{equation}\label{eq:counts}
 (L_*-o(1))\U_i(n)\le N_i(n;1)\le(U+o(1))\U_i(n).
\end{equation}
For $R=q_1q_2$, $q_1\le q_2$, write $\xi(R)=\log(\log q_2/\log q_1)$. For every fixed finite union $E$ of bounded intervals in $[0,\infty)$ the number of such witnesses with $\xi(R)\in E$ is at most
\[
 \left(\int_E \kappa\big(1/(1+e^z)\big)\dd z+o(1)\right)\U_i(n),
\]
where, for $0\le v\le1/2$,
\begin{equation}\label{eq:kappa}
 \delta_*(v)=\max\left(0,\min\left(\frac{5v-2}{12},\frac{3-5v}{22}\right)\right),
 \qquad \kappa(v)=\frac{2}{1/2+\delta_*(v)} .
\end{equation}
In particular $N_i(n;b)\ge(L_b-o(1))\U_i(n)$ for fixed $8/9\le b\le1$.
\end{thm}
\noindent For $2/5<v\le1/2$, $\delta_*(v)$ is Zhu's $g(v)$
\cite[\S2.4, Lemma C.3, (C.5)--(C.7)]{Zhu}, obtained from Maynard's
distribution estimate \cite[Proposition 5.3]{May}. Below this range we
use level $1/2$. Zhu's semiprime integral \cite[(C.16)]{Zhu} has
coefficient $4/T$ at level $T=1/2+\delta_*(v)$ in units of $H_N$.
Dividing by the full local series $2H_N$ gives $2/T$ as in
\eqref{eq:kappa}. Here the product residue varies with the sieve divisor.
Proposition~\ref{prop:bal} checks its projection onto the first modulus
and permits a different grouping of the prime factors on each region
of the simplex.

At level $1/2$ alone we obtain the same statements with $L_*$ replaced by $L_0=0.4007869$, interval coefficient $4|E|$ and lower coefficient $L_b^{(0)}=L_0-4\log(1/b)$ for $0<b\le1$. The sign bound uses $L_b^{(0)}$ whenever this is positive.

\key{Uniformity after summation.}In family II the slope of the prime form contains $\ell$. We sum the prime distribution errors over $\ell$ before applying the first sieve. After switching, only $4t$ remains as a fixed factor of the modulus. If the primes of $R$ split into two groups of sizes $y^{v+o(1)}$ and $y^{1-v+o(1)}$, where $y=x/\ell$ and $v\le1/2$, the best level available from the inequalities we use depends on $v$. It peaks at $v=8/17$. Varying the level reduces two costs on disjoint sets, the discarded semiprimes and the positive weights on triples.

\key{Can an additive penalty match a pair term?}An additional gain comes from counting pairs of small factors. For $k$ factors in one range and $j'$ in a second range our weight is
\[
 1-\tfrac35 k-\tfrac25 j'+\tfrac1{10}k(k-1).
\]

The last term requires a second lower sieve estimate. It also gives positive weight to some integers with six or more factors. Section~\ref{sec:weight} accounts for these integers. At level $1/2$ with switched coefficient $4$, Theorem~\ref{th:profiles} optimizes over all measurable additive penalties in \eqref{eq:functional}. The unique optimum is a half-penalty on one interval. The loss controls the square of the $L^1(\dd v/v)$ distance to that profile at a fixed cutoff near the optimum, and the squared displacement of the cutoff. At $b=19/21$ these estimates give
\[
 \underbrace{\max_{\alpha,w}\lb_\alpha(w)}_{0.38505498412\ldots}
 \ <\ \underbrace{4\log(21/19)}_{\text{rejection cost}}\ <\
 0.4007869\ <\ L^{\rm pair}.
\]
The two lower coefficients differ by more than $0.0157319$ before rejection. Section~\ref{sec:scope} shows what changes for the half-weight when the switched coefficient varies. Section~\ref{sec:variable} extends the comparison to all measurable additive penalties. At $b=8/9$ the gap persists even if we discount the cost of discarding semiprimes that have already incurred a penalty.

\subsection{Relation to earlier work}
Eliminating $d$ gives $tp-s\ell R=-(s+t)$ with $\ell=1$ in family I. For fixed admissible coefficients and right-hand side, Ross
\cite[Theorem 3.2 and the following paragraph]{Ross} gives a quantitative
lower bound up to a prime cutoff. He counts the two orders of distinct
factors separately and notes that his proof imposes a lower bound on both
factors. For small solutions see Coleman \cite{Coleman}, as described by
Meng \cite[p.~400]{Meng}. Meng's Theorem~1 allows $P_k$ with $k\ge3$
and an exceptional set of coefficients. A lower bound on a prefix alone
cannot be differenced to give one on a dyadic interval. Here we retain
both the interval and the congruence in $d$, allow the coefficients to
vary with $n$ and sum over a prime divisor of $m$ in family II.

We use Chen's switching method \cite{Chen,Halb} in the affine setting of Matomäki and Shao \cite[Hypothesis 6.3, Theorem 6.4 and Appendix A]{MS}. Their result for subpolynomial coefficients requires distribution hypotheses. The formulation of Bienvenu, Shao and Teräväinen \cite[Proposition 6.3]{BST} assumes slopes at most $\log x$. Sections~\ref{sec:first} and~\ref{sec:switch} give the required estimates with their dependence on the two slopes.

Positive terms counting pairs of prime divisors occur in Wu \cite[Lemma 2.2, terms $\Upsilon_5,\Upsilon_6$]{Wu} and Li and Liu \cite[Proposition 4.3, (4.18)]{LL}. After changing the band endpoints, $18W_2$ in \eqref{eq:weight} is a two-band instance of Wenqi Zhu's formula \cite[\S8.1, (8.1)]{Zhu}. The seven-band weight of Su and ChatGPT \cite[p.~2]{Su} already counts pairs within and across bands and charges the positive excess. Zhu credits this construction in \cite[\S8 and reference 28]{Zhu}. Wang, T.~Zhu and Song \cite[Theorem 1.1 and (5.2)]{WZS} count unordered pairs within one exponent band in a quadratic weight for a fixed even total, obtaining the ratio exponent $0.745928$. Our comparison concerns the value of this choice in the two affine counts and the exact optimum of a specified additive functional.

In the notation $(1+a)$ for a Goldbach result, the factor-ratio exponent is $b=a-1$. Li and Liu \cite[Theorems 1.1 and 1.2]{LL} treat a prescribed total ($b=0.9$) and shift two ($b=0.75$). For a fixed even total, Chan \cite[Theorem 1.1 and Corollary 1.4]{Chan} gives $b=3/4$ and the refinement $b=0.74816865$. Guo et al.\ \cite[Theorem 3.12]{GL} report $b=0.699998$ for sufficiently large prescribed even totals. See also their \S2.2 and Proposition 2.3 for the cost of the excluded sector. Here the total varies with both parameters in \eqref{eq:transport}.

For an even total $V$, our construction has at most $\tau(V)$ witnesses, since each possible divisor $10s+1$ of $V$ determines $n$ and then $d$. In fact the ordered pair recovers $d=m-1-9(p+1)$ even if the total has not been specified. Arneth \cite[Proposition 10.1, (10.2)]{Arneth} uses the projector $(1-\lambda(m))/2$ to remove semiprimes from a Goldbach complement. The subsequent lower bound there requires additional hypotheses. Our sign is on the two neighbours in \eqref{eq:transport}. A mean over all representations of a given total need not control this thin selection.

There is also a size restriction on any transport through the same square class. Write $\sfpart(r)$ for the squarefree kernel in $r=\sfpart(r)z^2$ and $D(n)=4st$. If $u,v>0$ are integers with $u+v\le Z$ and $\sfpart(uv)=\sfpart(D(n))$, then $\sqrt{D(n)/\sfpart(D(n))}\gg X^2/Z$ for $X\le n<2X$. By \cite[Lemma 2.2]{Sq}, applied to $G(n+1)=D(n)$ with $G(r)=r(r-1)(3r-1)(3r-2)$, the number of such origins is
\[
 \ll_\eps X^\eps\bigl(X^{2/3}+Z/X\bigr).
\]
Indeed, use the smaller of $X^{1/3}$ and a sufficiently small multiple of $X^2/Z$ as the tail parameter, using the trivial bound below one. This explains the variable total for $u=p+1$, $v=m-1$. The estimate concerns square classes and is independent of primality.

\section{How the singular series affects the signs}\label{sec:harm}
We first deduce Theorem~\ref{th:signs} from Theorem~\ref{th:count}. Put $W(n)=\prod_{r>2,\,r\mid st(s+t)}(1+1/(r-2))$ and let $W_z$ retain only primes $r\le z$.
\begin{lem}\label{lem:period}
For each fixed progression of modulus $q$ and each fixed $z\ge3$,
\[
 \limsup_{H\to\infty}\frac{\sum_{n\in\mathcal N_H}(W(n)-W_z(n))/n}
 {\sum_{n\in\mathcal N_H}1/n}\ll_q z^{-1}.
\]
\end{lem}
\begin{proof}
For odd $r$, the polynomial $st(s+t)$ in $n$ has at most six roots modulo $r$, say $\nu_r$. Its three factors are nonzero polynomials modulo $r$ after clearing powers of two. For a fixed truncation, the Chinese remainder theorem gives the mean over a period as
$\prod_{2<r\le z}(1+\nu_r/(r(r-2)))$.
To pass to the full product on $n\le X$, truncate at $z_X=c_0\log X$ with $c_0$ small enough that the period is at most $X^{1/2}$. The logarithm of the omitted factor is $O(\log X/(z_X\log z_X))=o(1)$ uniformly, since $st(s+t)\ll X^6$. Positivity bounds the relative error from an incomplete period by $O(X^{-1/2})$. The ordinary prefix mean of $W$ thus converges to the full product. The tail of that mean beyond $z$ is $O(1/z)$.

More precisely, if $A(X)=\sum_{n\le X}(W-W_z)(n)=\delta_z X+o_z(X)$, partial summation over $(u,v]$ gives a main term $\delta_z\log(v/u)$ and an error bounded, for any $\eta>0$, by $O_{z,\eta}(1)+\eta\log(v/u)$ once $u\ge1$. The same conclusion holds when the first integer is one. Restrict the nonnegative numerator to the progression and use $\sum_{n\in\mathcal N_H}1/n=q^{-1}\log(v/u)+O_q(1)$, adjusting the left endpoint at one. Let $\eta$ tend to zero.
\end{proof}
For fixed $z$, split the progression according to a period of $W_z$. Every nonempty resulting class has divergent harmonic mass. The integer $1$, if present, has negligible weight for fixed $z$. The progression version of the quartic estimate \cite[Theorem 1.1 and Corollary 1.2]{Quartic} gives each sign limiting lower proportion at least $\rho$ on every such class. The finite positive combination preserves the lower bound. Now use Lemma~\ref{lem:period} and $W\ge1$, then let $z\to\infty$. In both families this gives
\[
 \liminf_{H\to\infty}
 \frac{\sum_{n\in\mathcal N_H,\ C(n)=\sigma}\U_i(n)/n}
 {\sum_{n\in\mathcal N_H}\U_i(n)/n}\ge\rho.
\]

Write $r_H$ for this quotient and $Z_H=\sum_{n\in\mathcal N_H}\U_i(n)/n$.
Let $A_H$ and $B_H$ be the sums of $N_i(n;b)/n$ over the selected sign
and its complement, respectively, each divided by $Z_H$.
Uniformity in Theorem~\ref{th:count} gives a common $\varepsilon_H\to0$
with $A_H\ge(L_b-\varepsilon_H)r_H$ and
$B_H\le(U+\varepsilon_H)(1-r_H)$. For large $H$ we have
\[
 \frac{A_H}{A_H+B_H}\ge
 \frac{(L_b-\varepsilon_H)r_H}
 {(L_b-\varepsilon_H)r_H+(U+\varepsilon_H)(1-r_H)}
 = f_b(r_H)+o(1).
\]
Since $L_b>0$, the denominator on the right is bounded away from zero
uniformly on $0\le r_H\le1$. Monotonicity of $f_b$ proves \eqref{eq:signs}.
These two inequalities alone allow equality in the limiting transfer
when the selected origins all have the lower multiplicity and the others
the upper one, in local units. We first take the limit in $H$ for each
periodic truncation. No signed estimate with a growing modulus is needed.

\begin{cor}\label{cor:words}
Under the hypotheses of Theorem~\ref{th:signs}, each prescribed word of four signs at $n,n+1,3n+1,3n+2$ has lower witness proportion at least $f_b(\rho/8)$. Each prescribed pair $(\lambda(s),\lambda(t))$ has lower witness proportion at least $f_b(\rho/2)$.
\end{cor}
\begin{proof}
Corollary 1.2 of \cite{Quartic} gives each word lower harmonic proportion at least $(1-B_0)/16=\rho/8$ on every fixed class. The same truncation and transfer apply. Since $\lambda(2)=-1$, each specified pair of values on $s,t$ groups four disjoint words. Combine them before the transfer.
\end{proof}
\noindent At $b=1$ these lower bounds exceed $0.24811\%$ and $1.09235\%$, respectively. Passing from $(s,t)$ to $(p+1,m-1)$ multiplies both signs by $\lambda(d)$. Only the product is preserved.

\section{The marked prime and the first sieve}\label{sec:first}
We work at fixed $n$, keeping every estimate uniform in \eqref{eq:setup}. Write $\ell=1$ for family I. For family II a prime $\ell\mid t$ cannot divide $m$, and if $\ell\mid s+t$, divisibility of $m$ forces $\ell\mid p$, impossible since $p>\ell$. Otherwise $\ell\mid m$ gives one class $j_0\pmod\ell$. Take $0\le j_0<\ell$, with $j_0=0$ when $\ell=1$. Put $j=j_0+\ell h$ and $y=x/\ell$. The original interval for $h$ differs from $[y,2y)$ by $O(1)$ integers, which we restore at the end. On this interval the forms are
\begin{equation}\label{eq:PR}
 \begin{aligned}
 P(h)&=Ah+P_*,& A&=4s\ell,& P_*&=(4j_0+2)s-1,\\
 R(h)&=Bh+R_*,& B&=4t,& R_*&=((4j_0+2)t+1)/\ell.
 \end{aligned}
\end{equation}
They are primitive, odd, and $\Delta=AR_*-BP_*=4(s+t)$. In particular $P_*$ is a unit modulo $\ell$ whenever $\ell>1$ is retained.

\subsection{Local factors and the two ends of the range}
Let $\nu(r)$ count the roots of $PR$ modulo a prime $r$. Write
\[
 \SSS_\ell=\prod_r\frac{1-\nu(r)/r}{(1-1/r)^2},
 \qquad \Y_\ell=\SSS_\ell\frac{y}{\log^2 y}.
\]
At $2$ the root count is zero. At an odd prime it is one if $r\mid st(s+t)\ell$ and two otherwise. This follows by reducing \eqref{eq:PR}, including when $r\mid A$ or $r\mid B$. Thus $\SSS_1=\SSS(s)$, and for allowed primes $\ell$
\begin{equation}\label{eq:ratio}
 \frac{\SSS_\ell}{\SSS(s)}=
 \begin{cases}
 1,&\ell\mid s,\\
 (\ell-1)/(\ell-2),&\ell\nmid s.
 \end{cases}
\end{equation}

\begin{lem}\label{lem:end}
For each $11<\ell\le x^{1/100}$, its total contribution to $N_{\mathrm{II}}(n;1)$ is $O(Y_s/\ell)$.
\end{lem}
\begin{proof}
For the allowed primes, sieve $P(h)R(h)$ by primes below $z=y^{1/100}$. All witnesses survive. At squarefree $e$ the remainder in counting the forbidden classes is $O(2^{\om(e)})$ by the Chinese remainder theorem. Apply Selberg's upper bound \cite[Theorem 30]{T4} with weight support $D_0=y^{1/4}$, omitting primes with no roots. The error is
$\ll\sum_{e\le D_0^2}\tau_3(e)2^{\om(e)}\ll y^{1/2}(\log y)^5$
on the squarefree support. The main term is bounded by the interval length divided by
\[
 \sum_{e\le D_0,\ e\mid\prod_{r<z}r}\ \prod_{r\mid e}\frac{\nu(r)}{r-\nu(r)}.
\]
In the unrestricted Euler product the normalized weights include each prime independently with probability $\nu(r)/r$. Thus the expectation of $\log e$ is bounded by $\sum_{r<z}2\log r/r=2\log z+O(1)$. Markov's inequality retains at least half the sum up to $D_0$. Consequently the upper bound is
$\ll y\prod_{r<z}(1-\nu(r)/r)+y^{1/2+o(1)}\ll\SSS_\ell y/\log^2 y$.
For the last inequality, omitted exceptional local factors are at least one, and the tail of the ordinary factors is bounded away from zero. This also covers $\ell\ge z$. Use \eqref{eq:ratio} and $\log y\asymp\log x$.
\end{proof}
Fix $J>6K+6$ and, for sufficiently large $x$, take the central range
\begin{equation}\label{eq:range}
 \mathcal M_x=\{\ell\in\PP:(\log x)^J<\ell\le x^{1/\log\log x}\},
\end{equation}
where $\PP$ denotes the primes. All these primes avoid $2st(s+t)$. By Mertens' theorem the reciprocal sums over the omitted ends of family II are each $O_J(1+\log\log\log x)$. Lemma~\ref{lem:end} therefore makes their total $o(Y_s\log\log x)$. On the central range $\log y\sim\log x$ uniformly. From \eqref{eq:ratio},
\begin{equation}\label{eq:sumY}
 \sum_{\ell\in\mathcal M_x}\Y_\ell
 =(1+o(1))Y_s\sum_{\ell\in\mathcal M_x}\frac{\ell-1}{\ell(\ell-2)}
 =(1+o(1))Y_s\log\log x .
\end{equation}

\subsection{The order of summation before switching}
For $\ell=1$ or $\ell\in\mathcal M_x$, fix $0<\eps<1/50$, put $D=y^{1/2-\eps}$ and set
\[
 X_P=\frac{\li(P(2y))-\li(P(y))}{\varphi(A)},\qquad
 g(e)=\ind_{(e,B\Delta)=1}\frac{\varphi(A)}{\varphi(Ae)} .
\]
Here $\li$ can be taken from $2$. Let $\mathcal A_e$ count $h\in[y,2y)$ with $P(h)$ prime and $e\mid R(h)$. If a prime of $e$ divides $B$ there is no root. A prime of $e$ dividing $\Delta$ but not $B$ would divide $P(h)$, which is larger than $|\Delta|$. In the remaining cases the divisibility selects one reduced class of $P$ modulo $Ae$. The class is still reduced when $e$ shares factors with $A$, since $P$ is primitive. Thus write
\[
 \mathcal A_e=g(e)X_P+\mathcal E_\ell(e).
\]
\begin{lem}\label{lem:bv}
For every fixed $M>0$,
\begin{equation}\label{eq:bv}
 \sum_{\ell\in\{1\}\cup\mathcal M_x}\
 \sum_{e\le (x/\ell)^{1/2-\eps}}
 (1+\om(e))^2\abs{\mathcal E_\ell(e)}
 \ll_{K,\eps,M} x(\log x)^{-M}.
\end{equation}
\end{lem}
\begin{proof}
Take $Z=16sx$. The discrepancy for a given $Ae$ is bounded by twice the maximal prime-counting discrepancy for that modulus up to $Z$, plus $O(1)$ for endpoints. The moduli satisfy
\[
 Ae=4s\ell e\le4s x^{1/2-\eps}\ell^{1/2+\eps}\le x^{1/2-\eps+o(1)} .
\]

At a fixed modulus $m_0$, the origin has already fixed $s$, and there are at most $1+\om(m_0)$ possibilities for $\ell$. Once $\ell$ is chosen, $e=m_0/(4s\ell)$ is fixed. The displayed weight covers one or two distinguished prime divisors of $e$, even if ordered. If a distinguished divisor also occurs in the residual sieve divisor, their product is still $e$ and the residual divisor is fixed once the distinguished primes are chosen. The combined multiplicity is $O(\log^3 x)$. Thus we first collect all choices of $\ell$ over the same modulus, including those with $\ell\mid e$. Apply maximal Bombieri--Vinogradov \cite[Theorem 9.2.1, (9.27)]{CM} with a logarithmic saving large enough to absorb both this multiplicity and $s\ll_K(\log x)^{2K}$. The endpoint errors contribute $O(x^{1/2+o(1)})$.
\end{proof}

We may discard any central $\ell$ whose inner sum exceeds $y/(\log x)^{30}$. The sum of their reciprocals is $O((\log x)^{30-M})$. Lemma~\ref{lem:end} applies to them, and \eqref{eq:sumY} is unchanged asymptotically. The unmarked index $1$ passes this test. In the rest of the counting argument we work with the remaining indices, at fixed $\eps$. We make no assertion of a level-$1/2$ estimate for every individual marked prime.

\subsection{Normalization and the available level}
Let $F_0=e^{-\gamma}F$, $f_0=e^{-\gamma}f$ be the normalized upper and lower linear sieve functions. We use
\begin{equation}\label{eq:rec}
 \begin{aligned}
 P_0(u)&=uF_0(u)/2=1 &&(1\le u\le3),&
 P_0'(u)&=p_0(u-1)/(u-1) &&(u>3),\\
 p_0(u)&=uf_0(u)/2=0 &&(1\le u\le2),&
 p_0'(u)&=P_0(u-1)/(u-1) &&(u>2).
 \end{aligned}
\end{equation}
Extend $P_0$ by one and $p_0$ by zero below the initial ranges. We use Iwaniec's linear sieve with well-factorable error \cite{Iwaniec} in the form of \cite[Lemma A.1]{MS}, with an auxiliary accuracy parameter fixed before $x\to\infty$. Its error terms are bounded in absolute value by a constant depending on that parameter times the sum of absolute remainders. Indeed the well-factorable coefficients there are bounded, by choosing a factorization with one level equal to one. In both sieve directions the prime densities are at most $1/(r-1)$ for odd $r$, and vanish at $2$. The requisite upper bound for products on all subintervals follows by comparison with Mertens' product, with an absolute constant.

For $z=y^\theta$ with $\theta>0$ bounded away from zero,
\begin{equation}\label{eq:local}
 \frac{A}{\varphi(A)}\prod_{r<z}(1-g(r))\sim\frac{e^{-\gamma}\SSS_\ell}{\log z}.
\end{equation}
Indeed, prime by prime, $(1-1/r)^{-\ind_{r\mid A}}(1-g(r))=(1-\nu(r)/r)/(1-1/r)$. All prime divisors of $AB\Delta$ are $y^{o(1)}$ on our range. Also $X_P\sim (A/\varphi(A))y/\log y$. Interchanging $A,B$ gives the corresponding normalization after switching.

Fix zero, one or two distinct prime divisors of $R$, of product $Q$ and exponents $v=\log q/\log y$ bounded below by a positive constant. Sift $R/Q$ up to $z=y^\theta$, with residual level $D/Q$. The main term in units $\Y_\ell$, before summing over the distinguished primes, has the upper or lower coefficient
\begin{equation}\label{eq:rule}
 \frac{1+o(1)}{Q}\cdot
 \frac{2\mathcal F((1/2-\eps-\sum v)/\theta)}{1/2-\eps-\sum v},
 \qquad \mathcal F=P_0\ \text{or}\ p_0,
\end{equation}
with an arbitrarily small additive sieve tolerance times $1/Q$ on compact ranges of positive residual level. Indeed the conditional density at squarefree $e$ is $g(Qe)/g(Q)$. Here $g(Q)\sim1/Q$, and the conditional density at $q\mid Q$ for another copy of $q$ is $1/q$. This changes the local product by $1+o(1)$. Remainders are indexed by $Qe\le D$ and sum within Lemma~\ref{lem:bv}.

For an upper estimate use $z'=\min\{z,\sqrt{D/Q}\}$. This enlarges
the sifted set and ensures $2\le z'\le\sqrt{D/Q}$ as required by
\cite[Lemma A.1]{MS}. If the cutoff changes, the new parameter
$\log(D/Q)/\log z'$ is exactly $2$. The denominator in \eqref{eq:rule}
is the residual level exponent and stays fixed. The coefficient is
unchanged because $P_0$ equals one up to $3$, with the extension after
\eqref{eq:rec}. For example, at $v=7/22$ and $\theta=1/11$ the original
parameter is $2-11\eps$. For a lower estimate we use zero when the
parameter is at most two.

For lower estimates we first take compact subsets of the positive region. Summation over the marked primes gives the product of the measures $\dd v/v$ by Mertens' theorem, with the appropriate ordering. One can first fix boxes in exponent space and use the least available level on each. Refining the boxes gives the same integrals by continuity.

\section{Switching to products of primes}\label{sec:switch}
Write $v_j=\log q_j/\log y$. On the limiting simplex $v_1+\cdots+v_r=1$ put
\[
 \dd\omega_r=\frac{\dd v_1\cdots\dd v_{r-1}}{v_1\cdots v_r}.
\]
We integrate on the ordered simplex $v_1\le\cdots\le v_r$, unless labels are explicitly used. Boundary conventions have no effect when the relative boundary has measure zero.
\Needspace{9\baselineskip}
\begin{prop}\label{prop:sw}

Fix $2\le r\le11$ and a closed subset $\mathcal D$ of the ordered simplex bounded away from its coordinate hyperplanes. Let $\eta_H>0$ tend to zero independently of $n$ and $\ell$. The number of $h\in[y,2y)$ for which $P(h)$ is prime and $R(h)$ is a product of $r$ distinct primes whose ordered exponent vector has distance at most $\eta_H$ from $\mathcal D$ is at most
\begin{equation}\label{eq:sw}
 \left(4\int_{\mathcal D}\dd\omega_r+o(1)\right)\Y_\ell .
\end{equation}

The estimate is uniform for $n$ in \eqref{eq:setup} and $\ell\in\{1\}\cup\mathcal M_x$, including any indices discarded before switching.
\end{prop}
\begin{proof}
Put $Z=By$ and $\mathcal J=[By+R_*,2By+R_*)$. The modulus on this side is $Be$, with $B=4t$ independent of $\ell$. For a distribution theorem for distinct prime products see \cite[Theorem 3.2]{LPS}. To avoid any extra uniformity requirement on moving box edges we apply the convolution form of Bombieri--Vinogradov \cite[Theorem 16]{T3} directly.

\key{An outer cover by labelled boxes.}
Take all permutations of the ordered region. Partition the prime ranges into half-open intervals of ratio $1+\eta$ with $0<\eta<1/10$ fixed. Retain the boxes meeting the required constraints, including membership of the product in $\mathcal J$. In each retained box take all labelled tuples, and divide their count by $r!$. A product of distinct primes that we seek has all $r!$ permutations present. We may include repetitions inside the majorant. The number of boxes is $O_{r,\eta}((\log y)^r)$ and their product ranges lie in the interval obtained by enlarging both endpoints of $\mathcal J$ by relative $O_r(\eta)$.

Let $b_m$ count the labelled products in one such box, with the factor $1/r!$ included, and $M=\sum b_m$. Isolating one prime interval expresses the sequence as a convolution of two bounded sequences of lengths $U_1,U_2$ with $U_1U_2\asymp_{r,\eta} Z$ and $U_i\ge y^{c_1}$ for some fixed $c_1>0$. The grouped coefficient is bounded by the number of permutations. The isolated prime indicator satisfies the Siegel--Walfisz hypothesis in \cite[(25)]{T3} uniformly. For moduli up to any fixed log power use the two endpoint estimates, and for larger moduli use the trivial bound for a class and $1/\varphi(q)\ll\log\log(3q)/q$, choosing the log power large enough. Removing primes dividing an auxiliary integer $\le O_{r,\eta}(Z)$ costs $O(\log Z)$. The two square norm hypotheses follow from boundedness. For any fixed $M_0>0$ we obtain
\begin{equation}\label{eq:convolution}
 \sum_{q\le BD}\max_{(a',q)=1}
 \left|\sum_{m\equiv a'\ (q)}b_m-
 \frac{1}{\varphi(q)}\sum_{(m,q)=1}b_m\right|
 \ll_{M_0,r,\eta,c_1,\eps} Z(\log Z)^{-M_0}.
\end{equation}
Indeed $BD\le Z^{1/2-\eps/2}$ eventually. All logarithmic costs, including $B$ and the box count, can be absorbed. In particular for fixed $\eta$ the sum of errors over the boxes is $o(y/\log^2 y)$ by choosing $M_0>2K+r+5$.

\key{Reduced classes and the main term.}
Sieve the sequence on integers $h$ with weights $b_{R(h)}$ to remove small prime divisors of $P(h)$. The outer cover allows some $h$ outside the original interval. All remain of order $y$. For squarefree $e$ with $(e,A\Delta)=1$, the condition $e\mid P(h)$ selects one reduced class of $R(h)$ modulo $Be$, also when $(e,B)>1$. If a prime of $e$ divides $A$, the condition is impossible. A prime dividing $\Delta$ but not $A$ would have to divide $R(h)$, contrary to its large prime factors. Thus the main mass is $M/\varphi(B)$ with local density
$\widetilde g(e)=\ind_{(e,A\Delta)=1}\varphi(B)/\varphi(Be)$.

The primes dividing $B$ are too small to divide a product in the box. For every $D'\le y$, with $c_1$ decreased if necessary, the error from replacing the coprime mass by $M$ satisfies
\begin{align*}
 \sum_{e\le D'}\frac{1}{\varphi(Be)}
       \sum_{\substack{m\\(m,Be)>1}}b_m
 &\ll_{r,\eta} Z\sum_{p'\ge y^{c_1}}\frac1{p'}
       \sum_{\substack{e\le D'\\p'\mid e}}\frac1{\varphi(Be)}\\
 &\ll Z(\log y)^{O(1)}\sum_{p'\ge y^{c_1}}\frac1{(p')^2}
 \ll Z y^{-c_1}(\log y)^{O(1)} .
\end{align*}
Here $p'$ runs over primes. The first step counts multiples using $b_m\ll_r1$. In the second write $e=p'j$ and use $\varphi(Be)\ge\varphi(B)\varphi(p')\varphi(j)$ and $\sum_{j\le y}1/\varphi(j)\ll\log(2y)$. The bound remains negligible after summing over the boxes.

\key{Mass of the boxes.}
The prime number theorem in the fixed-ratio intervals replaces the sum of all box masses by the integral of $\prod_i(\mathrm d t_i/\log t_i)$ over their union, divided by $r!$, with uniform relative error $o(1)$. Use $m=\prod t_i$ and $v_i=\log t_i/\log y$ for $i<r$. The Jacobian in the last coordinate is $t_r/m$ at fixed $t_1,\ldots,t_{r-1}$. The integrand becomes
\[
 \frac{\dd m}{\log y}\frac{\dd v_1\cdots\dd v_{r-1}}{v_1\cdots v_{r-1}(\log m/\log y-\sum_{i<r}v_i)}.
\]
Throughout the cover $\log m/\log y=1+o(1)$. The widths in exponent space tend to zero. The integrand in the exponent variables is bounded there, so decreasing neighbourhoods of the closed region have limiting mass equal to its mass. Ordering faces have measure zero. The interval in $m$ has length at most $(1+O_r(\eta))Z$. Consequently the total mass is at most
$(\int_{\mathcal D}\dd\omega_r+O_r(\eta)+o(1))Z/\log y$, with the constant allowed to depend on the lower exponent bound.

Finally sieve $P$ up to $D^{1/2}$. Its prime values survive. Use \eqref{eq:local} with $A,B$ interchanged, $F_0(2)=1$ and the preceding mass bound. Division by $\Y_\ell$ gives the coefficient $2/(1/2-\eps)$. Let the sieve tolerance and $\eta$ tend to zero, then let $\eps$ decrease to zero. All bounds are uniform on the central range and for $\ell=1$.
\end{proof}

\subsection{Choosing the level from the two group sizes}
For a vector $\mathbf v$ on the simplex and a nonempty proper subset $S$ of the labels, set
\[
 v_S=\min\left(\sum_{j\in S}v_j,\,1-\sum_{j\in S}v_j\right),\qquad
 \kappa_{\rm best}(\mathbf v)=\min_S \kappa(v_S).
\]
We use the grouping principle of \cite[Lemmas 4.1 and 8.3, Appendix C]{Zhu} with an affine residue class. The definition of $\kappa$ in \eqref{eq:kappa} comes from optimizing the split of the modulus. The first modulus must receive a single reduced residue class valid for every second modulus.

\begin{prop}[Variable switched coefficient]\label{prop:bal}
Under the hypotheses of Proposition~\ref{prop:sw}, the bound in \eqref{eq:sw} can be replaced by
\[
 \left(\int_{\mathcal D}\kappa_{\rm best}(\mathbf v)\dd\omega_r+o(1)\right)\Y_\ell .
\]
One may instead prescribe any particular split in each of finitely many regions with null boundaries.
\end{prop}
\begin{proof}
\key{The modulus inequalities.}
Put $X=By$. First fix one point and one split, and write $v=v_S$. We use the group with larger exponent as the Siegel--Walfisz sequence of scale $N=X^{1-v+o(1)}$. If $\delta_*(v)>0$, choose any $0<\delta<\delta_*(v)$. At level $D'=y^{1/2+\delta}$ the two parts of the modulus will have exponents $\gamma_1,\gamma_2>0$ with $\gamma_1+\gamma_2=1/2+\delta$. The strict inequalities required by \cite[Proposition 5.3]{May}, before allowing for small losses, are
\begin{equation}\label{eq:conditions}
 7\gamma_1+12\gamma_2<4,\qquad
 \gamma_1+2\delta<1-v,\qquad \gamma_1<v .
\end{equation}
Eliminating $\gamma_2$ leaves exactly
\[
 \frac25+\frac{12}5\delta<\gamma_1<\min(v,1-v-2\delta).
\]
This is precisely the interval in \cite[(C.7)]{Zhu} with $u=v$. Its two upper bounds give the two branches of \eqref{eq:kappa}. Its upper endpoint is at most $1/2$, so $\gamma_2>0$. The limiting constraints meet at $v=8/17$, where $\delta_*=1/34$. We always use a level strictly inside the admissible range.

\key{The two sequences.}
Use the labelled boxes of Proposition~\ref{prop:sw}. For a box meeting a sufficiently small neighbourhood of the fixed point, use the same split and the same $\gamma_1,\gamma_2$. Strictness gives a common margin in \eqref{eq:conditions} for the whole neighbourhood. The exponent diameters of the boxes tend to zero and $\log X\sim\log y$. Subdivide the group products into dyadic intervals, with the longer scale denoted by $N$ and the other by $M'$. Thus $M'N\asymp X$, and $\log N/\log X$ lies as close to $1-v$ as needed by shrinking the neighbourhood. Each coefficient counts labelled factorizations subject to the individual prime intervals and the group cut. Both are bounded by $r!$ and we retain the overall factor $1/r!$.

The coefficient on the $N$ side satisfies the Siegel--Walfisz condition of \cite[Definition 1, (4.1)]{May}. Fix all but one prime in this group. The free prime is restricted to a subinterval at scale $V\ge y^{c_1}$, with $O_r(N/V)$ possible fixed tuples. If their product shares a prime with the class modulus $q$ or the auxiliary integer $d_0$, both sums vanish. Otherwise invert the fixed product modulo $q$. For $q\le(\log X)^C$ use Siegel--Walfisz at both endpoints, deleting primes dividing $d_0$ at cost $O(\omega(d_0))$ per tuple. For larger $q$ use $O(V/q+1+V/\varphi(q))$. Taking $C$ large in terms of $J$ and summing gives $O_J(N\tau(d_0)^{O(1)}(\log N)^{-J})$ for every fixed $J$.

\key{Factorization of the sieve remainder.}
Sieve $P(h)$ up to $z=(D')^{1/2}$ at the chosen level $D'$. Replace the coprime mass by the full mass using the preceding double sum and the boundedness of the sieve coefficients. For a dyadic piece let $E(q,a')$ be its class discrepancy with the coprime mean, as in \eqref{eq:convolution}. For squarefree $e$ coprime to $A\Delta$, put
\[
 h_e\equiv-P_* A^{-1}\pmod e,\qquad
 a_e\equiv Bh_e+R_*\pmod {Be}.
\]
The class is reduced since $(R_*,B)=1$ and $Aa_e\equiv\Delta\pmod e$. In the two excluded cases both the sifted mass at $e$ and its prescribed main term vanish, as in Proposition~\ref{prop:sw}.

Each remaining signed error sum in \cite[Lemma A.1]{MS} has the form
\[
 \sum_{\substack{e\mid\prod_{p'<z}p'\\(e,A\Delta)=1}}
 \lambda^+(e) E(Be,a_e),\qquad
 \lambda^+(e)=\sum_{\substack{ij=e\\ i\le y^{\gamma_1},\ j\le y^{\gamma_2}}}u_i v_j,\quad |u_i|,|v_j|\le1.
\]
We used well-factorability at $D'=y^{\gamma_1}y^{\gamma_2}$ before taking absolute values. In particular the factorization is applied to the coefficients of the signed sum, with the support conditions on $ij$ retained. For each admitted pair define two moduli, denoted locally by $q_1,q_2$, by
\[
 q_1=(B/2)i,\qquad q_2=2j .
\]
This is an injection with $q_1q_2=Be$ and both moduli at least two. The congruence $h_e\equiv h_i\pmod i$ implies $a_e\equiv Bh_i+R_*\pmod {q_1}$. More precisely $a_e\equiv Bh_i+R_*\pmod{Bi}$ and $q_1\mid Bi$. Thus for fixed $q_1$ a single reduced class works for all admitted $q_2$, even when $(B,e)>1$. The pair of moduli determines $(i,j)$, so no uniqueness of the factorization of $e$ is needed.

After taking absolute values and enlarging to complete dyadic blocks, each block is bounded by
\begin{equation}\label{eq:may}
 \sum_{q_1\sim Q_1}\sup_{(b_0,q_1)=1}
 \sum_{q_2\sim Q_2}
 \sup_{\substack{(a',q_1q_2)=1\\a'\equiv b_0\bmod q_1}}
 |E(q_1q_2,a')|\ll_J X(\log X)^{-J}.
\end{equation}
To check \cite[Proposition 5.3]{May}, write $Q_1Q_2=X^{1/2+\delta'}$. The dyadic blocks satisfy $Q_i\le X^{\gamma_i+o(1)}$, hence $\delta'\le\delta+o(1)$, including the factor $B$. Therefore \eqref{eq:conditions} gives, with a fixed sufficiently small $\epsilon_0>0$,
\[
 Q_1^7Q_2^{12}<X^{4-10\epsilon_0},\qquad
 Q_1 X^{2\delta'+\epsilon_0}<N<X^{1-\epsilon_0}/Q_1 .
\]
Decreasing either dyadic scale only relaxes these tests. No coprimality between $q_1$ and $q_2$ is required in that estimate. Here both moduli are even.

\key{From one split to the integral.}
At fixed box ratio and sieve tolerance, choosing $J$ large in \eqref{eq:may} pays for $B$, the boxes and the dyadic decompositions. By the mass calculation in Proposition~\ref{prop:sw}, \eqref{eq:local} and $P_0(2)=1$, the coefficient on this neighbourhood is $2/(1/2+\delta)$ after removal of the tolerances.

Fix a desired error $\varepsilon>0$ in the coefficient. At each point of $\mathcal D$ choose a minimizing split. If $\kappa_{\rm best}>4-\varepsilon/2$, the coefficient $4$ of Proposition~\ref{prop:sw} suffices on a neighbourhood. Otherwise choose $\delta<\delta_*(v)$ close enough that $2/(1/2+\delta)$ is within $\varepsilon/2$ of the value at the point. Continuity and the strict inequalities give a neighbourhood with error at most $\varepsilon$. Compactness gives a finite cover. Take a fine fixed grid so that
$\mathcal D\cap Q$ for each closed cell $Q$ meeting $\mathcal D$ lies
in one such neighbourhood, with a fixed split or the level-$1/2$ estimate.

For each cell apply the local bound to the shrinking neighbourhood of
$\mathcal D\cap Q$ in the ambient exponent space and to its labelled
copies. An admissible tuple need not lie on the simplex. A nearest point
in $\mathcal D$ belongs to some closed cell, so these neighbourhoods cover
every admissible tuple. Overlaps of distinct limiting pieces lie on grid
faces or ordering faces, of zero simplex measure. The outer box estimate
of Proposition~\ref{prop:sw} therefore permits all boundary boxes to be
included on each relevant side. Sum the bounds, let $H\to\infty$ first, then remove the sieve and box tolerances and let $\varepsilon\downarrow0$. This proves the claimed integral without requiring uniformity as the margin in \eqref{eq:conditions} vanishes.
\end{proof}

\key{A fixed split for comparison.}
For $5/11\le v\le1/2$, the single choice $(\gamma_1,\gamma_2)=(9/20,7/100)$, $\delta=1/50$, satisfies \eqref{eq:conditions}. Indeed the first left side is $3.99$, and $\gamma_1+2\delta=0.49<1/2$, $\gamma_1<5/11$. The resulting coefficient is $50/13$ throughout this interval.

\subsection{The cost of restricting the ratio}\label{sec:cost}

Repeated prime factors of a rough $R$ can be handled before switching. The number of integers up to $O(By)$ divisible by $q^2$ for some $q\ge y^u$, $u>0$ fixed, is $O(By^{1-u}+\sqrt{By})$, which is $o(\Y_\ell)$. For two ordered primes, putting $v=v_1$ gives
\begin{equation}\label{eq:xi}
 \xi=\log((1-v)/v)+o(1),\qquad
 \left|\dd\log((1-v)/v)\right|=\frac{\dd v}{v(1-v)}.
\end{equation}

For two factors $v=1/(1+e^\xi)+o(1)$. Applying Proposition~\ref{prop:bal} to the closure of each interval and using \eqref{eq:xi} proves the interval estimate of Theorem~\ref{th:count}. Endpoints have zero mass.
A semiprime is discarded precisely for $0\le\xi<\log(1/b)$. For $b\ge8/9$ the lower endpoint in $v$ is at least $8/17$. Hence the applicable branch is $\kappa(v)=44/(14-5v)$ and the cost is bounded by $C_b$ of \eqref{eq:cost}. With the fixed split the corresponding cost bound is $(50/13)\log(1/b)$ for $b\ge5/6$.

\key{What happens just below $8/9$?}
At $b=8/9$ the lower endpoint crosses the maximum of $\delta_*$.
For $2/3\le b<8/9$ the same interval estimate gives the cost
\[
 \widehat C_b=C_{8/9}+
 \int_{b/(1+b)}^{8/17}\frac{24\dd v}{(4+5v)v(1-v)}.
\]
At $b=0.88857$ even replacing the extra coefficient by $4$ leaves
\[
 L_*-\widehat C_b>0.00145565-4\left(\frac{8}{9b}-1\right)
 =\frac{322044569}{15994260000000}>0.00002013 ,
\]
using $\log r\le r-1$. Integrating both branches gives
$L_*-\widehat C_b>0.000100087839056$ at this same $b$. With this
lower coefficient the transfer in Section~\ref{sec:harm} gives at
least $0.00057\%$ for each sign. The function $L_*-\widehat C_b$
is strictly increasing. Its unique zero lies in
$(0.88854646,0.88854647)$ by Appendix~\ref{app:num}.
This zero concerns the lower estimate with the stated $L_*$.
The actual counts may stay positive well beyond it.

\section{A lower bound using pairs of small factors}\label{sec:weight}
Use the three cutoffs
\[
 a=\frac1{11},\qquad c=\frac3{16},\qquad \beta=\frac7{22}=\frac12-2a.
\]
First impose $P^-(R)\ge y^a$. For family I the semiprimes with a factor in $[x^a,(4x)^a)$ have limiting exponent on one face and cost $o(\Y_1)$ by Proposition~\ref{prop:sw} and the square estimate. Prime $R$ cannot lie there. This permits restoring $H^a$ after the lower bound. We may ignore square multiples when classifying the factorizations. In applying the sieve we keep them in the full sums. The error is negligible by the square estimate, since all weights are bounded on rough integers.

\subsection{The gain and its cost}
Let $k$ count the prime factors with exponent in $[a,c)$ and $j'$ those in $[c,\beta)$. Set
\begin{equation}\label{eq:weight}
 W_2=1-\frac35 k-\frac25 j'+\frac1{10}k(k-1)
     =\frac{(k-2)(k-5)}{10}-\frac25 j'.
\end{equation}

On squarefree integers, multiplying by $18$ puts this weight in the notation of \cite[\S8.1, (8.1)]{Zhu}. Numbering our two bands from one, take
\[
 \phi_1=54/5,\quad \phi_2=36/5,\quad \psi_{11}=18/5=2\phi_1-18,
\]
with other pair and higher coefficients zero. Indeed $18k(k-1)/10=(18/5)\binom{k}{2}$ and $\phi_1+\phi_2=18$. Our band endpoints differ from those in the numerical tables of \cite{Zhu}.

A prime or a semiprime has weight at most one. For three or more factors we subtract the positive part. The quadratic term lets us impose a larger penalty on small factors while recovering weight when two occur together. In particular two small factors with no middle one give zero, and so do one small and one middle factor. This is the reason for the coefficient $1/10$.

Write $\dd\mu(v)=\dd v/v$ and
\[
 M(u,v)=\int_u^v\frac{2P_0((1/2-t)/a)}{1/2-t}\dd\mu(t).
\]
Using \eqref{eq:rule} on the three terms of degrees zero and one gives a lower coefficient
$4p_0(11/2)-3M(a,c)/5-2M(c,\beta)/5$.
For the last term, mark two distinct factors in $[y^a,y^c)$ in order, and use the lower sieve at $y^a$ on the remaining cofactor. This gives the extra coefficient $Q_2/10$, where
\begin{align}
 Q_2
 &=\int_{[a,c]^2}\frac{2p_0((1/2-v-w)/a)}{1/2-v-w}\dd\mu(v)\dd\mu(w)\notag\\
 &=4\int_{2a}^{\beta}
 \frac{p_0((1/2-t)/a)}{t(1/2-t)}
 \log\frac{\min(c,t-a)}{\max(a,t-c)}\dd t .\label{eq:pair}
\end{align}
The integrand in the first line vanishes at $v+w\ge\beta$ in the limiting sieve. In the second line $t=v+w$ and $v$ runs from $\max(a,t-c)$ to $\min(c,t-a)$. There is no factor $1/2$ because $k(k-1)$ counts ordered pairs. The diagonal $q=q'$ is excluded, and its reciprocal-square sum is negligible.

\subsection{The triples}
For three ordered factors let $J_0(u)$ be the mass with all exponents at least $u$, and $J_1(a,\beta)$ the mass with exactly one below $\beta$, that one at least $a$. Integrating the middle exponent from $v$ or $\beta$ up to $(1-v)/2$ gives
\[
 J_0(u)=\int_u^{1/3}\frac{\log((1-2v)/v)}{v(1-v)}\dd v,\qquad
 J_1(a,\beta)=\int_a^\beta\frac{\log((1-v-\beta)/\beta)}{v(1-v)}\dd v.
\]
On the limiting triple simplex the positive weight equals
\[
 \tfrac45\ind_{\text{all three}\,\ge\beta}
 +\tfrac25\ind_{\text{exactly two}\,\ge\beta}
 +\tfrac15\ind_{\text{all three}\,\ge c}.
\]
Indeed three exponents below $\beta$ cannot sum to one. With two below $\beta$, the weight is positive only if both are in $[c,\beta)$. Proposition~\ref{prop:sw} now charges
\begin{equation}\label{eq:triples}
 T_3=\tfrac45\bigl(4J_0(\beta)+2J_1(a,\beta)+J_0(c)\bigr).
\end{equation}

\subsection{When the weight becomes positive again}
For at least four factors and $k=0$, a positive weight requires $j'\le2$. Even the smallest possible total exponent is then at least $2c+2\beta>1$. For $k=1$ positivity requires $j'=0$, excluded by $a+3\beta>1$. For $2\le k\le5$ the weight is nonpositive.

For $k=6$ positivity requires $j'=0$, and $6a+2\beta>1$. For $k\ge7$, $7a+2c>1$. Thus each remaining positive configuration has either all factors small, or exactly one additional factor. Eleven factors force the single limiting point $(a,\ldots,a)$ and have negligible mass by Proposition~\ref{prop:sw}. Larger numbers of factors are impossible for large $y$.

To keep the ordering factors explicit, define for $r\ge1$
\[
 B_r(l,h)=\int_{[a,c]^r}\frac{\ind_{l\le u<h}}{u}\prod_{i=1}^r\dd\mu(v_i),
 \qquad u=1-\sum_{i=1}^r v_i ,
\]
where the integrand is zero off the indicated set. Write $w_k=(k-2)(k-5)/10$. An upper cost for all remaining configurations is
\begin{equation}\label{eq:tail}
 T_{\ge6}=4\sum_{k=6}^{10}
 \frac{w_k\{B_{k-1}(a,c)+B_k(\beta,1)\}+(w_k-2/5)B_k(c,\beta)}{k!}.
\end{equation}
When all $k$ factors are small, the last coordinate is determined by the others but the measure is symmetric in all $k$ labels. With one additional factor, its interval specifies it uniquely and the $k$ small labels can again be permuted. Both cases therefore have denominator $k!$.

Combining the estimates, the lower coefficient in units $\Y_\ell$ is
\begin{equation}\label{eq:lower}
 L^{\rm pair}=4p_0(11/2)-\tfrac35M(a,c)-\tfrac25M(c,\beta)
 +\tfrac1{10}Q_2-T_3-T_{\ge6}.
\end{equation}

By Appendix~\ref{app:num}, $0.400786908237513<L^{\rm pair}<0.400793961362527$. In particular the level-$1/2$ result holds with $L_0=0.4007869$.

\subsection{A fixed split on a strip}
We first quantify the saving from the single split in Section~\ref{sec:switch}. We give the calculation also for an additive weight used in Section~\ref{sec:scope}. Write $w=v_3$ and take the strip
\begin{equation}\label{eq:strip}
 \frac5{11}\le w\le\frac6{11},\qquad
 a'\le v_1\le1-w-T,\qquad v_2=1-w-v_1 .
\end{equation}
For $(a',T)=(a,\beta)$ or $(19/200,5/16)$ we have $v_1<T\le v_2\le w$. Indeed $1-5/11<2T$, $1-5/11-a'\le5/11$ and $1-6/11-T>a'$. The coordinate $w$ alone gives a balanced split. Integration in $v_1$ gives the ordered mass
\[
 J(a',T)=\int_{5/11}^{6/11}\frac{\log F(w)}{w(1-w)}\dd w,\qquad
 F(w)=\frac{(1-w-T)(1-w-a')}{Ta'}.
\]
The function $\log F$ is nonnegative and concave. Integrating its chord and using $1/(w(1-w))\ge4$ gives
\begin{equation}\label{eq:chord}
 J(a',T)\ge\frac2{11}\log\big(F(5/11)F(6/11)\big).
\end{equation}
The two products are $300/49$ and $32139121/5285401$, respectively.

For $(a,\beta)$, the weight in \eqref{eq:weight} is at least $2/5$ throughout the strip. Partition the triple region at the weight boundaries and the edges of \eqref{eq:strip}, taking closures of the pieces. Shared faces have zero mass. On the pieces inside the strip we replace the coefficient $4$ by $50/13$ in the upper bound for the positive weight. Thus \eqref{eq:triples} can be reduced by at least
\[
 \frac2{13}\cdot\frac25 J(a,\beta)>0.020273702674 .
\]
This is a saving in an upper estimate. We need no lower bound for the actual number of triples. Since $0.4007869+0.020273702674>0.42106$, the fixed split gives the lower coefficient $0.42106-(50/13)\log(1/b)$ for $5/6\le b\le1$.

\subsection{Integrating the saving over the positive triples}\label{sec:integrate}
We now return to the coefficient $L^{\rm pair}$ of \eqref{eq:lower}, before making any saving. Write the ordered exponents as $(u,v_2,w)$, where $v_2=1-u-w$. Isolate the largest prime. The gain per unit of positive triple weight is
\[
 g(w)=4-\kappa(\min(w,1-w)).
\]
It vanishes outside $2/5<w<3/5$. On this interval $w>\beta$ and $u\le(1-w)/2<\beta$, so the positive weight in Section~\ref{sec:weight} reduces to
\begin{equation}\label{eq:twoind}
 (W_2)_+=\tfrac25\ind_{v_2\ge\beta}+\tfrac15\ind_{u\ge c}.
\end{equation}
The two terms can both contribute. When $u\ge c$ and $v_2\ge\beta$, for example, the weight is $3/5$.

At fixed $w$ the ordering and roughness require
$\max(a,1-2w)\le u\le(1-w)/2$. For the first indicator in \eqref{eq:twoind}, replace the upper limit by $1-w-\beta$. For the second, replace $a$ by $c$ in the lower limit. Define
\[
 \mathcal J(w;l,r)=
 \begin{cases}
 \displaystyle\log\frac{r(1-w-l)}{l(1-w-r)} & (l<r),\\
 0 & (l\ge r).
 \end{cases}
\]
On a nonempty interval, integrating $1/[u(1-u-w)]$ gives $\mathcal J/(1-w)$. The saving is therefore
\begin{equation}\label{eq:gains}
\begin{aligned}
 S_1&=\int_{2/5}^{3/5}\frac{g(w)}{w(1-w)}
       \mathcal J\big(w;\max(a,1-2w),1-w-\beta\big)\dd w,\\
 S_2&=\int_{2/5}^{3/5}\frac{g(w)}{w(1-w)}
       \mathcal J\big(w;\max(c,1-2w),(1-w)/2\big)\dd w,\\
 S&=\tfrac25 S_1+\tfrac15 S_2>0.048458269945701 .
\end{aligned}
\end{equation}
Indeed, use the specified split in Proposition~\ref{prop:bal} separately on the closures of the two regions in \eqref{eq:twoind}. The same null-boundary argument applies to the faces where exponents coincide. Appendix~\ref{app:num} gives the numerical bounds.
Thus $L^{\rm pair}+S>0.4007869+0.048458269945701>L_*$. The strip calculation is already covered by this use of the largest prime and is never added a second time. Discarding semiprimes affects a disjoint set and costs at most $C_b$.

\section{Upper bound and assembly}\label{sec:upper}
We use switching also for part of the upper bound. Split at $z_0=y^\delta$ with $\delta=1/9$. If $P^-(R)<z_0$, the retained $R$ must be a semiprime whose smaller exponent is in $[a,\delta)$ up to boundary errors. Equations~\eqref{eq:sw} and \eqref{eq:xi} bound this part by
\[
 4\int_a^\delta\frac{\dd v}{v(1-v)}=4\log(5/4)
\]
in our units. The upper sieve on the rest gives $4P_0(9/2)$. It counts integers with more than two prime factors.

To remove a disjoint subset of these, specify the two least primes of $R$ with exponents $t<w$ in
\[
 \delta<t<w,\qquad t+3w<1/2.
\]
Sift the remaining cofactor up to the second prime. The cofactor exceeds one, and the specified pair is unique for squarefree $R$. On any interior compact set the lower sieve has parameter greater than two for small enough $\eps$. By \eqref{eq:rule} and exhaustion the coefficient to remove is at least
\begin{align}
 D_\delta&=\int_\delta^{1/8}\int_t^{(1/2-t)/3}
 f_0\left(\frac{1/2-t-w}{w}\right)\frac{\dd w\dd t}{tw^2}\notag\\
 &=2\int_2^{5/2} f_0(u)\log\frac{7}{2(u+1)}\dd u.\label{eq:removed}
\end{align}
Indeed $u=(1/2-t)/w-1$, and the remaining integral in $t$ runs from $\delta$ to $1/(2(u+2))$ with density $1/(t(1/2-t))$. The upper coefficient is therefore
\begin{equation}\label{eq:upper}
 U^{\rm split}=4P_0(9/2)+4\log(5/4)-D_\delta<5.968545 .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{th:count}]

For fixed level loss $\eps$, fixed sieve tolerance and fixed boxes, the estimates hold with errors uniform over all origins and all retained indices. For family I use $\Y_1=Y_s$. For family II sum first over the retained central indices using \eqref{eq:sumY}. The missing ends and exceptional indices have negligible mass by Lemmas~\ref{lem:end} and~\ref{lem:bv}. Restoring the endpoints of the $h$ intervals costs $O(1)$ in family I and $O(x^{1/100})$ in family II. All these estimates precede the limit in $H$. Then refine the boxes, exhaust any interior compact regions at fixed level, take the sieve tolerance to zero and finally let $\eps\downarrow0$. The integrands are bounded on the relevant compact exponent ranges, with a continuous zero extension of the lower sieve terms. This gives \eqref{eq:lower} and \eqref{eq:upper} in the two units. For the variable split make the finite subdivision in Proposition~\ref{prop:bal} before the limit in $H$ and remove its tolerance last. Equation~\eqref{eq:gains} improves the lower bound in both families. The interval estimate from \eqref{eq:xi} and \eqref{eq:cost} now gives the selected count.
\end{proof}

\section{What additive penalties can achieve}\label{sec:profile}

Half-weights on a single interval are classical Kuhn-type weights.
Matomäki and Zuniga--Alterman \cite[Hypothesis 3.1, Example 3.4(ii) and \S\S6--8]{MZ}
allow variable levels and compare several choices of weight. We ask whether
any measurable additive penalty can improve upon the best interval half-weight
in \eqref{eq:functional}. Both levels are fixed at $1/2$ and every switched
region is charged at coefficient $4$. We characterize equality and bound
the deficit for near-maximizers. Corollary~\ref{cor:add} returns to
the variable estimate for one explicit profile. Proposition~\ref{prop:variable} gives a uniform bound for the corresponding class of profiles.

\subsection{The functional}
Let $1/11\le\alpha\le1/4$, $h_0=1/3$, $I=[\alpha,h_0]$ and $J=[\alpha,1/2)$. Let $w$ be measurable with $0\le w\le1$, zero outside $J$. Sift to $y^\alpha$, then use weight $1-\sum_{q\mid R} w(\log q/\log y)$. For interval step functions supported away from $1/2$, \eqref{eq:rule} and \eqref{eq:sw} give the following coefficient, which we also define for arbitrary measurable $w$.
\begin{align}
 \lb_\alpha(w)={}&4p_0(1/(2\alpha))-4\int_J D_\alpha(v)w(v)\dd\mu(v)\notag\\
 &-4\sum_{j=3}^{10}\int_{\substack{\alpha\le v_1\le\cdots\le v_j\\ \sum_i v_i=1}}
 \left(1-\sum_{i=1}^j w(v_i)\right)_+\dd\omega_j,
 \qquad D_\alpha(v)=\frac{P_0((1/2-v)/\alpha)}{1-2v}.
 \label{eq:functional}
\end{align}

Here $z_+=\max(z,0)$ and a divergent direct penalty gives value $-\infty$. Rank eleven contributes at most a null set. All simplex marginals have bounded densities with respect to $\dd\mu$ since the coordinates are at least $1/11$. The direct kernel, however, diverges at $1/2$. For finite penalty one may truncate the profile below $1/2$ and then approximate in $L^1(\dd\mu)$ by step functions or by Lipschitz profiles with the same range. The direct term converges by truncation and boundedness on each truncated interval. The other terms converge by the marginal bounds and the Lipschitz property of the positive part. This gives the same supremum for all three classes. Arithmetic applications here use step functions.

\Needspace{10\baselineskip}
\begin{thm}\label{th:profiles}

For $1/11\le\alpha\le 51/500$, the functional \eqref{eq:functional} has the unique maximizer, up to null sets,
\[
 w_\alpha(v)=\tfrac12\ind_{[\alpha,\theta(\alpha)]}(v),\qquad
 \frac{1-\theta(\alpha)}{1-2\theta(\alpha)}
 =\log\frac{1-\theta(\alpha)-\alpha}{\alpha},\qquad
 3/10<\theta(\alpha)<1/3.
\]

For every such $\alpha$ and every admissible $w$,
\begin{equation}\label{eq:stability}
 \lb_\alpha(w_\alpha)-\lb_\alpha(w)\ge
 \frac1{110}\left(\int_J|w-w_\alpha|\dd\mu\right)^2.
\end{equation}
Over $1/11\le\alpha\le1/4$ there is exactly one maximizing cutoff $\alpha_*$. It belongs to the first range and satisfies
\begin{equation}\label{eq:cap}
\begin{aligned}
 0.0948119578666246 &< \alpha_* < 0.0948119578666247,\\
 0.3124362562709055 &< \theta(\alpha_*) < 0.3124362562709057,\\
 0.385054984120574 &< \max_{\alpha,w}\lb_\alpha(w)<0.385054984120593 .
\end{aligned}
\end{equation}
If $\lb_\alpha(w)\ge0.38$ then $\alpha\le0.102$, and one may add $60(\alpha-\alpha_*)^2$ to the right of \eqref{eq:stability} when the first term on the left is replaced by the global maximum.
\end{thm}
\noindent In particular,
\[
 \max_{\alpha,w}\lb_\alpha(w)<4\log(21/19)<0.4007869<L^{\rm pair}.
\]
With this common subtraction, the quadratic weight gives a positive margin at $19/21$. Even the best additive profile in \eqref{eq:functional} falls short. The gap between the two unadjusted coefficients exceeds $0.0157319$.

\subsection{The triple marginal and a rank-one kernel}
Set
\[
 \ell_z(v)=\frac{1}{1-v}\log\frac{1-v-z}{z},\quad
 e(v)=\ell_\alpha(v)-D_\alpha(v),\quad K(u,v)=\frac1{1-u-v}.
\]
Within this section $\ell_z$ is a real function. Put $B_\alpha=4p_0(1/(2\alpha))-4\int\dd\omega_3$, with coordinates at least $\alpha$. The sum of the three coordinate marginals on $J$ has density $\ell_\alpha$ with respect to $\dd\mu$. Indeed, fixing one coordinate at $v$ leaves the other two interchangeable, and
\[
 \frac12\int_\alpha^{1-v-\alpha}\frac{\dd u}{u(1-v-u)}=\ell_\alpha(v).
\]
Use $(1-S)_+=1-S+(S-1)_+$ on triples, with $S$ the sum of the three penalties. If two coordinates $u,v$ lie in $I$, the third is at least $1/3$. Except on a null set this pair is unique, and the excess is at least $(w(u)+w(v)-1)_+$. Discard the other excesses and the costs of ranks four and above. With $z=w(u)+w(v)-1$ this gives
\begin{equation}\label{eq:dual}
 \lb_\alpha(w)\le B_\alpha+4\int_J e w\dd\mu
        -2\int_{I^2}K(u,v)z_+\dd\mu(u)\dd\mu(v).
\end{equation}
The factor $2$ accounts for the two orders on the square. For $v\ge1/3$ in $J$ we have $e(v)<0$, since $(1-v)D_\alpha(v)\ge2>\log(19/3)\ge(1-v)\ell_\alpha(v)$.

Write $E=e_+$, $R_0=\int_I E\dd\mu$, $M_0=(1-2\alpha)\sup_I E^2$ and $T_0=\max(R_0,M_0)$. Choose the symmetric kernel
\[
 G(u,v)=\frac{E(u)E(v)}{T_0},\qquad
 0\le G\le \frac1{1-2\alpha}\le K,\qquad
 \int_I G(u,v)\dd\mu(u)=\frac{R_0}{T_0}E(v).
\]
Take these quotients to be zero when $T_0=0$. Replacing $Kz_+$ by $Gz$ in \eqref{eq:dual}, the positive part of the linear coefficient is at most $4(1-R_0/T_0)E$. As $w\le1$, we obtain
\begin{equation}\label{eq:kernel}
 \lb_\alpha(w)\le B_\alpha+4R_0-2R_0^2/T_0
 \le F_\alpha+2(M_0-R_0)_+,\qquad F_\alpha=B_\alpha+2R_0 .
\end{equation}
For computation, the full triple mass is $\frac12\int_I(\ell_\alpha+\ell_{h_0})\dd\mu$. Indeed almost every triple has either one or two coordinates in $I$. The first marginal counts it once or twice, respectively, and the second counts just the first case once more. Hence
\[
 F_\alpha=4p_0(1/(2\alpha))-2\int_I\big(\min(D_\alpha,\ell_\alpha)+\ell_{h_0}\big)\dd\mu .
\]
Appendix~\ref{app:capacity} bounds the last majorant of \eqref{eq:kernel} by $0.38$ strictly for $\alpha\ge0.102$. For $1/11\le\alpha\le0.102$ it gives $R_0>0$, $M_0/R_0<0.82$ and $e>0.4$ on $[\alpha,1/4]$.

\subsection{The half-weight and the deficit at a fixed cutoff}
Work in this first range. On $[1/4,1/2)$ one has $P_0((1/2-v)/\alpha)=1$. Thus
\[
 -(1-v)e(v)=\frac{1-v}{1-2v}-\log\frac{1-v-\alpha}{\alpha}.
\]
Its derivative is at least $4$. Substitution at $3/10$ and $1/3$ gives opposite signs, uniformly by monotonicity in $\alpha$. Its unique zero is $\theta=\theta(\alpha)$. For $\alpha\le1/10$ it is already negative at $0.304$, so $\alpha+3\theta>1$ throughout the first range.

At $w=w_\alpha$ the triple excess vanishes, since at most two coordinates are at most $\theta$. All higher costs vanish as well. A tuple of rank at least four with at most one such coordinate would have total at least $\min(4\theta,\alpha+3\theta)>1$. Thus $\lb_\alpha(w_\alpha)=B_\alpha+2R_0=F_\alpha$.

To quantify equality, keep the losses in \eqref{eq:dual}. Since $G\le0.82K$ and $T_0=R_0$, the row integral is exactly $E(v)$ and $Kz_+-Gz\ge G|z|/5$. Consequently, with $e_-=(-e)_+$,
\[
 F_\alpha-\lb_\alpha(w)\ge
 4\int_J e_-w\dd\mu+
 \frac25\int_{I^2}G(u,v)|w(u)+w(v)-1|\dd\mu(u)\dd\mu(v).
\]
Let $X,Y,Z$ be the values of $w$ at three independent draws from $E\dd\mu/R_0$. The identity
$2X-1=(X+Y-1)+(X+Z-1)-(Y+Z-1)$ gives
$2\mathbb E|X-1/2|\le3\mathbb E|X+Y-1|$. The double integral is $R_0\mathbb E|X+Y-1|$. It follows that
\[
 F_\alpha-\lb_\alpha(w)\ge\frac4{15}\int_J|e(v)|\,|w(v)-w_\alpha(v)|\dd\mu(v).
\]
On $J$ one has $|e(v)|\ge\frac32|v-\theta|$ by the bound on $[\alpha,1/4]$ and the derivative estimate above. The measure $|w-w_\alpha|\dd\mu$ has total mass $m_0$ and assigns at most $22t$ to $|v-\theta|\le t$, since $1/v\le11$. Integrating $(m_0-22t)_+$ over $t\ge0$ gives a first absolute moment at least $m_0^2/44$. This proves \eqref{eq:stability}, since $(4/15)(3/2)/44=1/110$. In particular equality in the maximization forces the stated half-weight almost everywhere.

\subsection{Optimizing the cutoff}
For the half-weight on $[\alpha,t]$ with $\alpha\le t\le1/3$ and $\alpha+3t>1$ the functional equals
\begin{equation}\label{eq:two}
 A(\alpha,t)=4p_0(1/(2\alpha))
 -\int_\alpha^t\frac{P_0((1/2-v)/\alpha)}{v(1/2-v)}\dd v
 -2J_1(\alpha,t)-4J_0(t),
\end{equation}
where $J_1$ uses the formula in Section~\ref{sec:weight}. Indeed triples with just one coordinate below $t$ retain weight $1/2$, and triples above $t$ retain weight one. At $(19/200,5/16)$ the value exceeds $0.38503959$ by Appendix~\ref{app:num}. This excludes $\alpha\ge0.102$ from the global maximum.

\key{A scalar derivative.}
Write $x=1/(2\alpha)$ in this argument, $t=\theta(\alpha)$ and
$V(\alpha)=A(\alpha,t)$. We have $\alpha+3t>1$. Differentiation
in \eqref{eq:two}, using the triple marginal at $t$, gives
\[
 A_t(\alpha,t)=\frac{2}{t}\big(\ell_\alpha(t)-D_\alpha(t)\big)=0.
\]
We may therefore differentiate with $t$ fixed. In the derivative
of the integral containing $P_0$, put $u=(1/2-v)/\alpha$. The
lower end in $u$ lies below $3$, and $x-1\leq 9/2$. Writing
$\Phi(\alpha)=\alpha(1/2-\alpha)V'(\alpha)$ gives
\begin{align*}
 \Phi(\alpha)
   &=-P_0(x-1)+(x-1)\int_3^{x-1}\frac{P_0'(u)}{x-u}\dd u
       +\frac{1-2\alpha}{1-\alpha}\log\frac{1-\alpha-t}{t}\\
   &=-1+\int_3^{x-1}\frac{\log(u-2)}{x-u}\dd u
       +\frac{1-2\alpha}{1-\alpha}\log\frac{1-\alpha-t}{t}.
\end{align*}
Here the direct term contributes $-2P_0(x-1)$ and the moving
lower endpoint contributes $P_0(x-1)$. In the second line we used
$(x-1)/(x-u)=1+(u-1)/(x-u)$ and $(u-1)P_0'(u)=\log(u-2)$.
On putting $s=x-u$, the last integral becomes
$\int_1^{x-3}\log(x-2-s)\dd s/s$. Its derivative in $x$ is
$2\log(x-3)/(x-2)$, and it vanishes at $x=4$. Thus
\[
 \Phi(\alpha)=2P_0(x-1)-3+
       \frac{1-2\alpha}{1-\alpha}\log\frac{1-\alpha-t}{t}.
\]
The derivative of the first term is
$-\log(x-3)/(\alpha^2(x-2))<-16$ since $x-3>1.9$, $\alpha\le0.102$ and $x-2\le3.5$.
Implicit differentiation yields
\[
 -2<t'=-\frac{1/\alpha+1/(1-\alpha-t)}
                {1/(1-2t)^2+1/(1-\alpha-t)}<0 .
\]
For the lower bound use $1/\alpha\leq 11<2/(1-2t)^2$ since $t>3/10$.
The logarithm in $\Phi$ is positive, its prefactor is positive and
decreasing, and the derivative of the logarithm is bounded above by
$2(2+10/3)<11$, since $1-\alpha-t>1/2$ and $t>3/10$.
Hence $\Phi'<-5$.

Appendix~\ref{app:capacity} gives opposite signs at the two endpoints of the bracket for $\alpha_*$ in \eqref{eq:cap}. Thus $V'$ passes from positive to negative exactly once. Since $\alpha(1/2-\alpha)\le0.041$ in the first range, integrating $|V'(\alpha)|\ge 5|\alpha-\alpha_*|/0.041$ between the cutoffs yields $V(\alpha_*)-V(\alpha)\ge60(\alpha-\alpha_*)^2$. Adding \eqref{eq:stability} completes the proof of Theorem~\ref{th:profiles}.

\clearpage
\section{Where the two improvements enter}\label{sec:scope}
At level $1/2$ the cost $4\log(10/9)>0.42144$ exceeds even the value of \eqref{eq:lower} before subtracting $T_{\ge6}$. To see what the aggregate inequalities allow, assign no mass to primes and density $4$ to semiprimes on $0\le\xi\le0.101$ in the units of one origin. The total is $0.404$. The smaller exponent $1/(1+e^\xi)$ exceeds $1/3$, so \eqref{eq:weight} and the optimizing half-weight both give weight one. This model meets the level-$1/2$ interval and total bounds yet loses all its mass at $9/10$. Proposition~\ref{prop:bal} rules it out.

The variable coefficient lowers the rejection cost at $9/10$ to $C_{9/10}=0.4008287129\ldots$. This still exceeds $L^{\rm pair}<0.400794$. The saving on triples alone raises the lower coefficient to $0.4492451$, above the cost $4\log(10/9)$. The effect of both changes is clearest at $8/9$, where
\[
 L^{\rm pair}< C_{8/9}=0.4477894435\ldots <0.4492451<4\log(9/8).
\]
Here each change on its own leaves a negative margin in these estimates. Together they leave $L_{8/9}=0.0014556564\ldots$.

\begin{cor}\label{cor:add}
In either family, the half-penalty on $[19/200,5/16]$ with the variable estimate of Proposition~\ref{prop:bal} gives $N_i(n;9/10)\ge(0.03114078-o(1))\U_i(n)$ and lower witness proportion at least $0.17911\%$ for each sign.
\end{cor}
\begin{proof}
Put $\alpha=19/200$ and $t=5/16$. The stronger roughness condition $P^-(R)\ge y^\alpha$ selects a subset of the original witnesses for all sufficiently large $H$. Since $\alpha+3t>1$, \eqref{eq:two} gives the level-$1/2$ coefficient, greater than $0.38503959$. With the fixed split, \eqref{eq:strip}--\eqref{eq:chord} already save $J(\alpha,t)/13>0.025246510759$ on triples. Subtracting $(50/13)\log(10/9)$ leaves more than $0.0050472$.

For the variable split, use the whole range $2/5<w<3/5$ instead. There $u<t<w$, so the positive triple weight is $\frac12\ind_{v_2\ge t}$. The saving is $S_1/2$ in \eqref{eq:gains} with $(a,\beta)$ replaced by $(\alpha,t)$. This exceeds $0.046929904865980$ by Appendix~\ref{app:num}. Subtracting $C_{9/10}$ now leaves more than $0.03114078$. The upper coefficient $U$ still bounds all the retained witnesses. Section~\ref{sec:harm} gives the asserted proportion.
\end{proof}
\noindent Corollary~\ref{cor:add} evaluates one profile with a variable cost.
The optimality and stability in Theorem~\ref{th:profiles} apply to
\eqref{eq:functional} with coefficient $4$ throughout. In both families the sign result concerns a weighted sample with varying total. It gives neither a lower proportion among prime cofactors alone nor cancellation of the quartic average.

\clearpage

\section{Additive penalties at a variable switched cost}\label{sec:variable}
Corollary~\ref{cor:add} gives a positive lower coefficient at $b=9/10$.
Can a different additive profile keep it positive at $b=8/9$?
We keep the direct term of \eqref{eq:functional} at level $1/2$ and
use the best split of Proposition~\ref{prop:bal} on every switched region.

\subsection{The comparison}
For $1/11\le\alpha\le1/4$, let $J=[\alpha,1/2)$ and let
$w\colon J\to[0,1]$ be measurable, extended by zero. Write $\dm(v)=\dd v/v$.
The ordered simplex $\sd_j$ has $\alpha\le v_1\le\cdots\le v_j$,
$\sum v_i=1$ and measure $\dd\omega_j=\dd v_1\cdots\dd v_{j-1}/(v_1\cdots v_j)$.
Use $\delta_*$ and $\kappa$ from \eqref{eq:kappa}. As in
Proposition~\ref{prop:bal}, $\best(\mathbf v)$ is the minimum of $\kappa$
at the smaller group sum over all partitions into two nonempty groups.
With $D_\alpha$ from \eqref{eq:functional} and the normalized sieve
functions of \eqref{eq:rec}, put
\begin{equation}\label{eq:var-objective}
\begin{aligned}
 \Lk(w)={}&4p_0(1/(2\alpha))-4\int_J D_\alpha(v)w(v)\dm(v)\\
 &-\sum_{j=3}^{10}\int_{\sd_j}\best(\mathbf v)
       \left(1-\sum_{i=1}^j w(v_i)\right)_+\dd\omega_j.
\end{aligned}
\end{equation}
The value is $-\infty$ for divergent direct penalty. At ratio $8/9$
the smaller exponent of a rejected semiprime lies in $D=[8/17,1/2)$
up to null boundaries. Its partner has zero penalty. Thus the corrected
coefficient is
\begin{equation}\label{eq:var-debit}
 \rk(w)=\Lk(w)-\int_D\frac{\kappa(v)}{1-v}(1-w(v))\dm(v).
\end{equation}
\begin{prop}\label{prop:variable}
With both suprema over the stated cutoffs and profiles,
\[
 0.43196949<\sup_{\alpha,w}\Lk(w)<0.436,\qquad
 \sup_{\alpha,w}\rk(w)<-0.011789 .
\]
The two-band quadratic weight \eqref{eq:weight} leaves more than $0.00145565$
in the same units after rejection.
\end{prop}
\noindent The upper bounds concern these lower-bound formulas.
They place no upper bound on the actual number of witnesses.

The key point is that the correction in \eqref{eq:var-debit} rewards
penalties only on $D$, where the direct cost is high. In
Section~\ref{sec:triplesplit} we show that even after this correction,
the direct cost there exceeds the combined savings on triples and
rejected semiprimes. We can then use a single kernel estimate in
Section~\ref{sec:allprofiles} for both suprema.

\newpage
\subsection{Which split is best on triples?}\label{sec:triplesplit}
Let $u\le v\le t$ with $u+v+t=1$ and $u\ge1/11$. Every split isolates
one coordinate. The largest coordinate $t$ always gives a minimizing split.

\begin{itemize}
\setlength{\itemsep}{2pt}
\item For $t\le8/17$ this follows from monotonicity of $\delta_*$ on
$[0,8/17]$.
\item For $8/17\le t\le9/17$ the gain $\delta_*(\min(t,1-t))$
is at least $1/44$. Both other coordinates are at most $9/17-1/11$,
where the first branch gives a gain strictly below $1/44$.
\item For $t\ge9/17$ we have $v\le8/17-1/11<2/5$, so the smaller
coordinates give no gain.
\end{itemize}
Set $r(t)=\kappa(\min(t,1-t))/4$. We have $17/18\le r\le1$,
and $r=1$ off $(2/5,3/5)$. On a triple, the coefficient
$\best$ is $4r(t)$ for $t$ the largest coordinate.

\key{The two marginals.}
Let $h=1/3$, $I=[\alpha,h]$. Fix one coordinate $v\in I$ and impose
a lower bound $z\in\{\alpha,h\}$ on both others. The larger of those
two, say $t$, is also a largest coordinate of the triple. Ordering the
other two therefore gives the density
\[
 m_z(v)=\int_{(1-v)/2}^{1-v-z}\frac{r(t)}{t(1-v-t)}\dd t
       =\ell_z(v)-d_z(v)
 \quad\text{relative to }\dm(v),
\]
where empty integrals are zero and
\begin{equation}\label{eq:var-marginal}
 \ell_z(v)=\frac{\log((1-v-z)/z)}{1-v},\qquad
 d_z(v)=\int_{\max(2/5,(1-v)/2)}^{\min(3/5,1-v-z)}
        \frac{1-r(t)}{t(1-v-t)}\dd t .
\end{equation}
Here $m_\alpha$ sums the three possible positions of the fixed
coordinate on the ordered simplex. Almost every triple has either
two coordinates in $I$, or one there with both others larger than $h$.
The first kind is counted twice by $m_\alpha$. The second is counted
once by each marginal. Consequently
\begin{equation}\label{eq:var-mass}
 \int_{\sd_3}r(v_3)\dd\omega_3
     =\tfrac12\int_I(m_\alpha+m_h)\dm .
\end{equation}

\key{The correction for rejected semiprimes.}
On $J\setminus I$ the weighted marginal is at most the unweighted
$\ell_\alpha$. Here $(1-v)D_\alpha(v)\ge2>\log(19/3)
\ge(1-v)\ell_\alpha(v)$. The triple term can thus repay at most
$4\ell_\alpha(v)$ per unit of penalty against a direct cost $4D_\alpha(v)$.
Equation~\eqref{eq:var-debit} repays a further $\kappa(v)/(1-v)$ on $D$.
Even there the net coefficient is negative, since
\[
 D_\alpha(v)\ge17,\qquad \ell_\alpha(v)<4,\qquad
 \frac{\kappa(v)}{1-v}\le8 .
\]
We will discard the costs of ranks above three before dropping these
nonpositive linear terms.

\newpage
\subsection{One bound for all measurable profiles}\label{sec:allprofiles}
Write $C=C_{8/9}=\int_D\kappa(v)\dm(v)/(1-v)$ and use $\eta=0$ or $1$.
To treat both cases at once set
\[
 \mathcal B_\eta=\Lk(w)+\eta\int_D\frac{\kappa(v)}{1-v}w(v)\dm(v).
\]
Thus $\mathcal B_0=\Lk(w)$ and $\mathcal B_1=\rk(w)+C$. Put
\[
 B=4p_0(1/(2\alpha))-4\int_{\sd_3}r(v_3)\dd\omega_3,\quad
 E=(m_\alpha-D_\alpha)_+,\quad R=\int_I E\dm.
\]
Writing $(1-S)_+=1-S+(S-1)_+$ on triples, with $S$ the sum of
the three penalties, retain the excess for pairs $u,v\in I$.
Their third coordinate is $1-u-v\ge h$ and is largest.
The pair is unique up to order off the null boundary. Dropping higher
costs, using the preceding sign check and writing $q=w(u)+w(v)-1$ gives
\begin{equation}\label{eq:var-pairbound}
 \mathcal B_\eta\le B+4\int_I Ew\dm-2\int_{I^2}K_r(u,v)q_+\dm(u)\dm(v),
 \qquad K_r(u,v)=\frac{r(1-u-v)}{1-u-v}.
\end{equation}
The factor $2$ accounts for the two orders on the square.
All these integrals are finite for finite direct penalty. The argument
uses only nonnegative integration and bounded marginals. It applies
directly to measurable profiles.

\key{A kernel with prescribed marginal.}
If $r(1-u-v)=1$, then $K_r^{-1}\le1-2\alpha$. Otherwise
$K_r^{-1}\le (3/5)(18/17)=54/85$. Set
\[
 M=\max(1-2\alpha,54/85)\|E\|_\infty^2,\qquad
 T=\max(M,R),\qquad G(u,v)=E(u)E(v)/T .
\]
Use zero quotients at $T=0$. We have $0\le G\le K_r$ and
$\int_I G(u,v)\dm(u)=R E(v)/T$.
Since $K_r q_+\ge Gq$, inequality~\eqref{eq:var-pairbound} gives
\[
 \mathcal B_\eta\le B+4(1-R/T)\int_I Ew\dm+2R^2/T
 \le B+4R-2R^2/T .
\]
By \eqref{eq:var-mass}, $F=B+2R$ has the form
\[
 F=4p_0(1/(2\alpha))-2\int_I
    \big(\min(D_\alpha,m_\alpha)+m_h\big)\dm .
\]
We conclude that
\begin{equation}\label{eq:var-upper}
 \mathcal B_\eta\le F+2R(1-R/T)\le F+2(M-R)_+.
\end{equation}

\key{After the ratio restriction.}
Appendix~\ref{app:variable} bounds the right side of \eqref{eq:var-upper} by $0.435943909150$.
Appendix~\ref{app:num} gives $0.447789443535803<C<0.447789443535804$.
With $L_*=0.4492451$ as in Theorem~\ref{th:count}, the additive and quadratic estimates therefore satisfy
\[
 \rk(w)\le 0.435943909150-C<-0.011789,\qquad
 L_*-C>0.00145565.
\]
For the lower bound on $\sup\Lk$, take
$w=\tfrac12\ind_{[19/200,5/16]}$, $\alpha=19/200$.
For a tuple of at least four factors, at least two coordinates are in
the interval. Otherwise the sum would exceed $\alpha+3(5/16)>1$.
Thus every cost above rank three vanishes.
By the optimal triple split, the proof of Corollary~\ref{cor:add} evaluates
\eqref{eq:var-objective} at this profile. Its two contributions exceed
$0.385039594917694$ and $0.046929904865980$ by Appendix~\ref{app:num}. This proves Proposition~\ref{prop:variable}.\hfill$\square$

\clearpage
\appendix
\small
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\section{Directed bounds for the counting constants}\label{app:num}
All decimals used as bounds are rational. The program \texttt{checks/bounds.py} encloses the integrals and then applies the monotone transfer function. We describe the error bounds so the computations can be reproduced independently.

\subsection{Single integrals}
From \eqref{eq:rec}, for $1\le s\le9/2$ and $2\le x\le11/2$,
\begin{align*}
 P_0(s)&=1+\int_3^s\frac{\log(u-2)}{u-1}\dd u,\\
 p_0(x)&=\log(x-1)+\int_3^{x-1}\frac{\log(u-2)}{u-1}
                           \log\frac{x-1}{u}\dd u ,
\end{align*}
where an empty integral is zero. For $M_\alpha(l,r)$, defined as $M(l,r)$ with $a$ replaced by $\alpha$, set $x=1/(2\alpha)$, $s_v=(1/2-v)/\alpha$. Integrating the constant part of $P_0$ up to $s_r$ and reversing the order in the rest gives
\[
 \frac{M_\alpha(l,r)}4=P_0(s_r)\log\frac{r(1/2-l)}{l(1/2-r)}
 +\int_{\max(3,s_r)}^{s_l}\frac{\log(u-2)}{u-1}
       \log\frac{(x-u)(1/2-l)}{ul}\dd u .
\]
In \eqref{eq:pair} split at $a+c$ and use $p_0(s)=\log(s-1)$ for $2\le s\le 7/2$. The integrals for $J_0,J_1,D_\delta$ also have only logarithms of ratios of affine functions and reciprocals of affine functions as factors.

On each subinterval use a coordinate $-1\leq z\leq1$ and bisect
until every affine factor has the form $A(1+Bz)$ with $A>0$ and
$|B|\leq1/3$. For $\log(1+Bz)$ and $1/(1+Bz)$ the uniform
remainder after degree $52$ is at most $(1/3)^{53}/(1-1/3)$.
Constant logarithms are reduced by powers of two to arguments
$y\in[1,2]$. For $q=(y-1)/(y+1)$ retain the odd powers up to
$81$ in $2\operatorname{arctanh}q$ and bound the tail by
$2q^{83}/(83(1-q^2))$. Round coefficients down to multiples
of $10^{-38}$, adding each rounding error to the uniform error.
For factors with coefficient norms $m_i$ in $\ell^1$ and uniform
errors $e_i$, use $\prod_i(m_i+e_i)-\prod_i m_i$ for the product
error. The resulting polynomial products are integrated exactly.

For a reciprocal include the prefactor $1/A$ in the remainder. The error of a log ratio includes both nonconstant remainders and the enclosure of the constant log ratio.

\subsection{The cost of six or more factors}
Use $G=14080$, $S=10^{10}$, $A=Ga$, $C=Gc$ and $B'=G\beta$, all integral. For $A\le j<C$ the mass of $[j/G,(j+1)/G)$ under $\dd v/v$ lies between $\lfloor S/(j+1)\rfloor/S$ and $\lceil S/j\rceil/S$. For the two bounds separately, form the polynomial with the respective integer numerators as coefficients of $z^j$. The coefficient of $z^m$ in the $r$th power, divided by $S^r$, bounds the combined mass of cells whose lower indices sum to $m$ in the corresponding direction. Integer multiplication with base $256^{42}$ is carry-free since both coefficient sums are below $S$ and $S^{10}<256^{42}$. Degrees above $G$ can be discarded after each product.

For $B_r(l,h)$ of Section~\ref{sec:weight} put $L=Gl$, $H'=Gh$, $p=G-m-r$ and $q=G-m$. The remaining coordinate times $G$ lies in $[p,q]$. For the upper sum retain every cell meeting $[L,H']$, multiply its integer mass by $G/\max(p,L)$ and round up. For the lower sum require $L\le p$ and $q<H'$, multiply by $G/q$ and round down. Divide each sum by $S^r$. All multipliers of the resulting integrals in \eqref{eq:tail} are nonnegative.

\subsection{The variable coefficient}
In \eqref{eq:gains} split the range in $w$ at $8/17,1/2,9/17$. The successive values of $4-g(w)$ are
\[
 \frac{24}{4+5w},\qquad \frac{44}{14-5w},\qquad
 \frac{44}{9+5w},\qquad \frac{24}{9-5w}.
\]
For $S_1$ also split at $(1-a)/2$ and stop at $1-a-\beta$. For $S_2$ split at $(1-c)/2$. The new endpoints are affine on each piece. Expand $\mathcal J$ as the sum of $\log(r/l)$ and $\log((1-w-l)/(1-w-r))$. The preceding rational integration rule then applies term by term. For Corollary~\ref{cor:add} the first integral uses the two changed cutoffs specified there.

\Needspace{6\baselineskip}
For $C_b$ we check the integral against the difference of the endpoint values of
\[
 \frac{22}{7}\log v-\frac{44}{9}\log(1-v)
   +\left(\frac{44}{9}-\frac{22}{7}\right)\log(14-5v).
\]
For the part below $8/17$ in $\widehat C_b$, use instead
\[
 6\log v-\tfrac83\log(1-v)-\tfrac{10}3\log(4+5v).
\]
For each piece the two enclosures must intersect. With the stated $L_*$,
the signs at the two endpoints of the bracket in Section~\ref{sec:cost}
are certified by
\[
 L_*-\widehat C_{0.88854646}<-1.69\cdot10^{-9},\qquad
 L_*-\widehat C_{0.88854647}>4.08\cdot10^{-8}.
\]
All comparisons use unrounded endpoints.

\subsection{Enclosures and transfer}
The following intervals have been rounded outwards. In the first row $L^{\rm pair}+T_{\ge6}$ is computed directly from the first five terms of \eqref{eq:lower}.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Lower endpoint & Upper endpoint\\
\midrule
$L^{\rm pair}+T_{\ge6}$ & $0.401205872064750$ & $0.401205872064751$\\
$T_{\ge6}$ & $0.000411910702224$ & $0.000418963827238$\\
$L^{\rm pair}$ & $0.400786908237513$ & $0.400793961362527$\\
$U^{\rm split}$ & $5.968544452211254$ & $5.968544452211255$\\
$A(19/200,5/16)$ & $0.385039594917694$ & $0.385039594917695$\\
$4\log(21/19)$ & $0.400333834227930$ & $0.400333834227931$\\
$\tfrac25 S_1$ & $0.037301715392651$ & $0.037301715392652$\\
$\tfrac15 S_2$ & $0.011156554553049$ & $0.011156554553050$\\
$S$ & $0.048458269945701$ & $0.048458269945702$\\
Saving in Corollary~\ref{cor:add} & $0.046929904865980$ & $0.046929904865981$\\
$C_{9/10}$ & $0.400828712934099$ & $0.400828712934100$\\
$C_{8/9}$ & $0.447789443535803$ & $0.447789443535804$\\
$\widehat C_{0.88857}$ & $0.449145012160943$ & $0.449145012160944$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Each result uses the unrounded intermediate intervals. For the two logarithms of endpoint products in \eqref{eq:chord} use the same constant-logarithm routine. The lower bounds for the proportions use $\rho=206085853/805306368$ and the stated rounded coefficients, enclosing the rejection cost upwards.

\key{Checking the margins.}
For the basic comparison we subtract the upper endpoint of the second
row from the lower endpoint of the first row. Even those displayed
endpoints give
\[
 0.401205872064750-0.000418963827238-0.4007869
       =0.000000008237512>0.
\]
At $b=8/9$ we can use the rounded coefficient $L_*$ directly.
Using the upper endpoint for the cost gives
\[
 0.4492451-0.447789443535804=0.001455656464196.
\]
Here the full saving $S$ enters once, before the subtraction of $C_b$.

\key{From counts to percentages.}
For a sign, a pair and a word use $r=\rho,\rho/2,\rho/8$, respectively.
If an interval $[l,h]$ encloses the lower coefficient after rejection
and $l>0$, monotonicity encloses the numerical guarantee in percent between
\[
  \frac{100rl}{rl+(1-r)U}
  \quad\text{and}\quad
  \frac{100rh}{rh+(1-r)U}.
\]
For example, substituting the preceding value at $8/9$ with $r=\rho$
gives more than $0.00838717\%$. Table~\ref{tab:shares} reports
$0.00838\%$. We compute the last two columns independently, since
using the printed value of the last column as input would discard
information. The program checks the rounding at both ends of each
enclosure. For a dash it checks the sign of the estimate, using the
monotonicity of the cost as $b$ decreases when appropriate.

\clearpage
\small
\section{Verification of the constant-coefficient comparison}\label{app:capacity}

The grid in B.1 excludes cutoffs and bounds the kernel. In B.2 we locate the optimum by rational bisection.

\subsection{Bounds for the rank-one kernel}
In \texttt{checks/profiles.cpp} let $W=66000$, $T=4W$ and $S=10^{13}$. Round lower bounds down and upper bounds up in units of $1/S$. Use nodes $i/T$ for $p_0,P_0$. Initialize them by \eqref{eq:rec}. To bound each increment beyond its initial range, set $j=i-T$ and use the bounds for the other function at $(j-1)/T$ and $j/T$, divided respectively by $j$ and $j-1$. These bounds follow from monotonicity of the numerator and denominator separately. To enclose $\log(i/(W/12))$ for $W/12\le i\le W$, integrate $1/x$ on each unit interval with the midpoint rule below and trapezoid rule above.

For $\alpha\in[A,B]$ and $v\in[l,h]\subset[A,1/3]$, the numerator of $D_\alpha$ lies between the tabulated bounds for $P_0$ at the nodes rounding $(1/2-h)/B$ down and $(1/2-l)/A$ up. Divide by $1-2l$ and $1-2h$, respectively. Enclose $\ell_\alpha$ by taking the smallest and largest log ratios and dividing by $1-l$ and $1-h$, respectively. For $\ell_{h_0}$ fix both cutoff endpoints at $1/3$. A negative lower estimate of a nonnegative logarithm may be replaced by zero.

Both grids have the steps shown below in units of $1/W$. Clip at the endpoints and split the $v$ grid also at $B$ and $1/4$. For each cutoff cell use the supremum bound for $E$ over $[A,1/3]$ and $1-2A$ in $M_0$. Bound $R_0$ and the integral subtracted in $F_\alpha$ from below on $[B,1/3]$ only. On each cell $[l,h]$ use $(h-l)/h$ as a lower bound for its mass. The positive initial term in $F_\alpha$ is bounded above at $A$.
\begin{center}\small
\begin{tabular}{@{}lcl@{}}
\toprule
Cutoffs & Step & Certified inequalities\\
\midrule
$[1/11,0.102]$ & $10$ & $M_0/R_0<0.814$, \quad $e>0.464$ up to $1/4$\\
$[0.102,0.11]$ & $2$ & $F_\alpha+2(M_0-R_0)_+<0.373277$\\
$[0.11,0.15]$ & $4$ & $F_\alpha+2(M_0-R_0)_+<0.335096$\\
$[0.15,1/4]$ & $10$ & $F_\alpha+2(M_0-R_0)_+<0.138281$\\
\bottomrule
\end{tabular}
\end{center}
The program checks strict positivity of the lower bound for $R_0$ before dividing. Its integer products use signed 128-bit intermediates.

\subsection{The maximizing cutoff}
Write $\alpha_-,\alpha_+$ for the two endpoints of the first bracket in \eqref{eq:cap}. The interval calculations in \texttt{checks/bounds.py} give
\begin{align*}
 1.97\cdot10^{-15} &< \Phi(\alpha_-) <1.98\cdot10^{-15},\\
 -4.34\cdot10^{-16} &< \Phi(\alpha_+) <-4.33\cdot10^{-16}.
\end{align*}
At each endpoint use $62$ bisections on $[3/10,1/3]$ for the strictly increasing equation defining $\theta$, testing the sign of the interval at every midpoint. Since $\theta$ decreases, the left endpoint of the bracket at $\alpha_+$ and the right endpoint at $\alpha_-$ enclose $\theta(\alpha_*)$. Call them $t_-,t_+$.

The direct term of \eqref{eq:two} decreases with $\alpha$. The subtracted integral $M_\alpha(\alpha,t)/2$ increases with $t$ and decreases with $\alpha$. For $J_1$, bound the interval and the parameter inside the logarithm separately. For instance its upper bound integrates $\log((1-v-t_-)/t_-)/(v(1-v))$ from $\alpha_-$ to $t_+$. Reverse the endpoint choices for the lower bound. The integrands are nonnegative even on the enlarged intervals, and $J_0$ decreases with its argument. Appendix~\ref{app:num}.1 then gives the last bracket in \eqref{eq:cap}.

\clearpage
\section{Directed verification of the variable-cost bound}\label{app:variable}
To verify \eqref{eq:var-upper} for all cutoffs in Proposition~\ref{prop:variable},
we use \texttt{checks/variable.cpp}. It uses integers with scale $10^{12}$
and 128-bit intermediate products. Lower bounds are rounded down and
upper bounds up. The following table gives the largest upper endpoint
over all cutoff cells in each range. The last column identifies a cell
by its left endpoint in units of $1/W$, $W=66000$.
\begin{center}
\small\begin{tabular}{@{}lrrcr@{}}
\toprule
Range of $\alpha$ & $\Delta\alpha\,W$ & $\Delta v\,W$ & Upper bound & Left index\\
\midrule
$[1/11,0.102]$ & 1 & 2 & $0.435943909150$ & 6258\\
$[0.102,0.11]$ & 2 & 2 & $0.422925071112$ & 6732\\
$[0.11,0.15]$ & 4 & 4 & $0.385606965830$ & 7260\\
$[0.15,1/4]$ & 10 & 10 & $0.192566707074$ & 9900\\
\bottomrule
\end{tabular}
\end{center}
\key{Sieve functions and logarithms.}
Start with $P_0=1$ up to $3$ and $p_0=0$ up to $2$. Beyond those
respective cutoffs $P_0'(s)=p_0(s-1)/(s-1)$ and
$p_0'(s)=P_0(s-1)/(s-1)$. Tabulate values at $i/(4W)$ through $11/2$.
For each step with $j=i-4W$, bound the increment by the other
function at the preceding shifted node divided by $j$ from below
and at the current shifted node divided by $j-1$ from above.
Use midpoint and trapezoid sums of $1/x$ on unit intervals for
$\log(i/(W/12))$. Enclose the numerators and positive denominators
of $D_\alpha,\ell_z$ separately on each cell, as in Appendix~\ref{app:capacity}.

\key{Enclosing the loss in \eqref{eq:var-marginal}.}
For $\alpha\in[A,B']$, $v\in[l,h']$, take $a=A,b=B'$ if $z=\alpha$
and $a=b=1/3$ otherwise. A lower sum uses $v=l$ in the integrand and
only rectangles contained in
\[
 [\max(2/5,(1-l)/2),\ \min(3/5,1-h'-b)] .
\]
An upper sum uses $v=h'$ in the integrand and every rectangle meeting
the interior of
\[
 [\max(2/5,(1-h')/2),\ \min(3/5,1-l-a)] .
\]
The integrand increases with $v$ at fixed $t$. Use rectangles of width
$1/2000$ from $2/5$ to $3/5$. On each, bound $t$ and $1-v-t$ separately.
For the gain $1-r(t)$ use both endpoints and include the value $1/18$
at either peak $8/17,9/17$ when present. The local minimum at $1/2$ is a
grid node. Each rectangle is rounded separately before forming prefix
sums. Subtracting two prefixes from the same column merely sums the
intervening rounded rectangles.

\key{Integrating in $v$.}
Split at $B'$ and clip at $1/3$. For $M$ use the entire interval
$[A,1/3]$ and $1-2A$. For lower bounds on $R$ and the integral
subtracted in $F$, use only $[B',1/3]$ with cell mass at least
$(h'-l)/h'$. Clip negative lower estimates of nonnegative marginals
to zero. Evaluate the leading term of $F$ from above at $A$.
These choices bound the right side of \eqref{eq:var-upper} throughout the cell.

\normalsize
\Needspace{7\baselineskip}
\pdfbookmark[1]{Computations and assistance}{comp}
\section*{Computations and assistance}

The verification archive \texttt{verification.zip} attached to the \href{https://doi.org/10.5281/zenodo.25165479}{Zenodo PDF} contains the integer and rational calculations of Appendices~\ref{app:num}, \ref{app:capacity} and~\ref{app:variable}, their reference outputs and finite tests of the local congruences, projection of classes and weight identities. These tests are separate from the analytic estimates. The proofs have not been formally verified.

OpenAI language models, including ChatGPT and Codex, provided substantial assistance with the mathematical arguments, the choice and comparison of weights, the literature review, the verification programs and the writing.

\clearpage
\pdfbookmark[1]{References}{refs}

\end{document}